\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18} 
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{NavyLink}{HTML}{1D3B60}
\definecolor{PlotBlue}{HTML}{1F4E79}
\definecolor{PlotRed}{HTML}{A63628}
\definecolor{PlotTeal}{HTML}{1E6B5C}
\definecolor{PlotSlate}{HTML}{5C6B7A}
\definecolor{PlotAmber}{HTML}{B36B00}

\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=NavyLink,
  citecolor=NavyLink,
  urlcolor=NavyLink,
  pdftitle={Exact Direct-Sum Defects, Multiplicity Saturation, and Six-Party AME Separation for the Planar Cut-Rank Integral on the Regular Hexagon},
  pdfauthor={Chris Heddon}
]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.14em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\AME}{AME}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\LeanSym}[1]{\textup{\texttt{\small #1}}}
\newcommand{\key}[1]{\mathrm{key}_{#1}}
\newcommand{\sdiag}[1]{\mathrm{shortDiag}_{#1}}
\newcommand{\mdiag}[1]{\mathrm{mainDiag}_{#1}}
\newcommand{\side}[1]{\mathrm{side}_{#1}}
\newcommand{\oth}[1]{\mathrm{other}_{#1}}

\newcommand{\valWeightS}{0.133975}
\newcommand{\valWeightP}{0.232051}
\newcommand{\valWeightH}{0.267949}
\newcommand{\valPairWin}{1.464102}
\newcommand{\valPairRun}{1.392305}
\newcommand{\valPairMar}{0.071797}
\newcommand{\valTripRun}{1.964102}
\newcommand{\valTripMar}{0.035898}
\newcommand{\valSatFour}{2.196152}
\newcommand{\valSatNine}{3.196152}
\newcommand{\valUwPairLead}{1.598076}
\newcommand{\valUwPairMar}{0.133975}
\newcommand{\valUwTripLead}{2.035530}
\newcommand{\valUwTripMar}{0.035530}

\newcommand{\valCrossLo}{7.76486096}

\newcommand{\valCrossHi}{7.764861}

\newcommand{\valCrossDeltaLo}{-2.548}
\newcommand{\valCrossDeltaHi}{269.148}

\newcommand{\PaperTableTwoInputOrbits}{%
  \begin{tabular}{@{}rrrrrrrrl@{}}
    \toprule
    $d$ & $G_2(A)$ & $G_2(B)$ & $G_2(C)$ & $E_2(A)$ & $E_2(B)$ & $E_2(C)$ & $E_2(B)-E_2(A)$ & $G_2 / E_2$ winner \\
    \midrule
    $2$ & $2.406146$ & $2.223702$ & $2.300786$ & $0.326705$ & $0.324243$ & $0.221344$ & $-0.002462$ & A / A \\
    $3$ & $2.827342$ & $2.536859$ & $2.604199$ & $0.747901$ & $0.737370$ & $0.524757$ & $-0.010530$ & A / A \\
    $7$ & $3.943193$ & $3.461906$ & $3.496906$ & $1.863751$ & $1.858785$ & $1.417464$ & $-0.004966$ & A / A \\
    $8$ & $4.131817$ & $3.627695$ & $3.658732$ & $2.052376$ & $2.053990$ & $1.579290$ & $0.001615$ & A / B \\
    $16$ & $5.129663$ & $4.537688$ & $4.553867$ & $3.050222$ & $3.110098$ & $2.474425$ & $0.059876$ & A / B \\
    $100$ & $7.807187$ & $7.131175$ & $7.133841$ & $5.727746$ & $6.038761$ & $5.054399$ & $0.311015$ & A / B \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\valTripleMarginGTwo}{0.121420}
\newcommand{\valTripleMarginETwo}{0.042467}

\newcommand{\PaperTableThreeInputMargins}{%
  \begin{tabular}{@{}rrrrrr@{}}
    \toprule
    $d$ & $G_3(\mathrm{key})$ & $E_3(\mathrm{key})$ & $\Delta G_3^{\min}(d)$ & $\Delta E_3^{\min}(d)$ & $G_3(\mathrm{key}) - G_3(\mathrm{other})$ \\
    \midrule
    $2$ & $3.724405$ & $0.428569$ & $0.121420$ & $0.042467$ & $0.159949$ \\
    $3$ & $4.282000$ & $0.986163$ & $0.265241$ & $0.094200$ & $0.343977$ \\
    $4$ & $4.758301$ & $1.462464$ & $0.382031$ & $0.140428$ & $0.480669$ \\
    $5$ & $5.156501$ & $1.860664$ & $0.459883$ & $0.180204$ & $0.581063$ \\
    $8$ & $6.042643$ & $2.746806$ & $0.611514$ & $0.265027$ & $0.763205$ \\
    $16$ & $7.402339$ & $4.106502$ & $0.794332$ & $0.399176$ & $0.953145$ \\
    $100$ & $11.058760$ & $7.762923$ & $1.035361$ & $0.743578$ & $1.178889$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableFiniteFrontier}{%
  \begin{tabular}{@{}clrrll@{}}
    \toprule
    $m$ & Exact $T^*(m)$ & Decimal & Max price & Peak $(u,p)$ & Attaining witness \\
    \midrule
    $1$ & $0$ & $0.000000$ & $4$ & $(16, 8)$ & $[\mathrm{key}_0]$ \\
    $2$ & $2\sqrt{3}-2$ & $1.464102$ & $4$ & $(20, 12)$ & $[\mathrm{key}_0, \mathrm{key}_1]$ \\
    $3$ & $2$ & $2.000000$ & $4$ & $(24, 12)$ & $[\mathrm{key}_0, \mathrm{key}_1, \mathrm{key}_2]$ \\
    $4$ & $3\sqrt{3}-3$ & $2.196152$ & $3$ & $(18, 12)$ & \texttt{budgetFourWitness} \\
    $5$ & $4-\sqrt{3}$ & $2.267949$ & $2$ & $(18, 8)$ & 3 opp.\ + 2 adj.-gap side pairs \\
    $6$ & $5/2$ & $2.500000$ & $2$ & $(18, 9)$ & 3 opp.\ + 3 adj.-gap side pairs \\
    $7$ & $1+\sqrt{3}$ & $2.732051$ & $2$ & $(18, 10)$ & 3 opp.\ + 4 adj.-gap side pairs \\
    $8$ & $2\sqrt{3}-1/2$ & $2.964102$ & $2$ & $(18, 11)$ & 3 opp.\ + 5 adj.-gap side pairs \\
    $9$ & $3\sqrt{3}-2$ & $3.196152$ & $2$ & $(18, 12)$ & All 9 disjoint two-side matchings \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableAMESeparation}{%
  \begin{tabular}{@{}rrrrrl@{}}
    \toprule
    $d$ & $F_S(Z_d) = 3d^{4/3}$ & $F_S(\mathrm{AME}) = d^2$ & Ratio $3d^{-2/3}$ & Rate ceiling & Spectral order \\
    \midrule
    $2$ & $7.559526$ & $4.000000$ & $1.889882$ & $1.459148$ & $F_S(Z_d) > F_S(\mathrm{AME})$ \\
    $3$ & $12.980246$ & $9.000000$ & $1.442250$ & $1.166667$ & $F_S(Z_d) > F_S(\mathrm{AME})$ \\
    $4$ & $19.048813$ & $16.000000$ & $1.190551$ & $1.062907$ & $F_S(Z_d) > F_S(\mathrm{AME})$ \\
    $5$ & $25.649639$ & $25.000000$ & $1.025986$ & $1.007970$ & $F_S(Z_d) > F_S(\mathrm{AME})$ \\
    $6$ & $32.708171$ & $36.000000$ & $0.908560$ & $0.973240$ & $F_S(Z_d) < F_S(\mathrm{AME})$ \\
    $7$ & $40.171555$ & $49.000000$ & $0.819828$ & $0.948954$ & $F_S(Z_d) < F_S(\mathrm{AME})$ \\
    $8$ & $48.000000$ & $64.000000$ & $0.750000$ & $0.930827$ & $F_S(Z_d) < F_S(\mathrm{AME})$ \\
    $16$ & $120.952421$ & $256.000000$ & $0.472470$ & $0.864787$ & $F_S(Z_d) < F_S(\mathrm{AME})$ \\
    $100$ & $1392.476650$ & $10000.000000$ & $0.139248$ & $0.785947$ & $F_S(Z_d) < F_S(\mathrm{AME})$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableUnequalPair}{%
  \begin{tabular}{@{}rrrrrrrl@{}}
    \toprule
    $q$ & $G_2^{\mathrm{uw}}$ & $G_2(A)$ & $G_2^{\mathrm{uw}}-G_2(A)$ & $E_2^{\mathrm{uw}}$ & $E_2(B)$ & $10^4(E_2^{\mathrm{uw}}-E_2(B))$ & Status \\
    \midrule
    $724$ & $21.232738$ & $20.346211$ & $0.886527$ & $19.380377$ & $19.380450$ & $-0.735266$ & Equal-wire B wins $E_2$ \\
    $725$ & $21.237148$ & $20.350253$ & $0.886895$ & $19.384832$ & $19.384620$ & $2.120991$ & Unequal-wire wins both \\
    $1000$ & $22.264700$ & $21.291915$ & $0.972785$ & $20.422999$ & $20.354687$ & $683.119435$ & Unequal-wire wins both \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableUnequalTriple}{%
  \begin{tabular}{@{}rrrrrrrl@{}}
    \toprule
    $q$ & $G_3^{\mathrm{uw}}$ & $G_3(\mathrm{key})$ & $10^4(G_3^{\mathrm{uw}}-G_3(\mathrm{key}))$ & $E_3^{\mathrm{uw}}$ & $E_3(\mathrm{key})$ & $E_3^{\mathrm{uw}}-E_3(\mathrm{key})$ & Status \\
    \midrule
    $243$ & $78.750100$ & $78.751049$ & $-9.490345$ & $75.694857$ & $75.455212$ & $0.239644$ & Equal-wire key wins $G_3$ \\
    $244$ & $78.808613$ & $78.808544$ & $0.684709$ & $75.753533$ & $75.512707$ & $0.240826$ & Unequal-wire wins both \\
    $1000$ & $98.906943$ & $98.556763$ & $3501.802697$ & $95.906739$ & $95.260926$ & $0.645813$ & Unequal-wire wins both \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperFigHexAndTransition}{%
  \begin{tikzpicture}[baseline=(current bounding box.center)]
    \begin{scope}[shift={(0,0)},scale=1.78]
      \draw[PlotSlate!45,thin] (0,0) circle (1);
      \foreach \i in {0,...,5} {
        \coordinate (v\i) at ({60*\i}:1);
      }
      \draw[PlotSlate!75,thick] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--cycle;
      \draw[PlotBlue,line width=1.6pt] (v0)--(v1);
      \draw[PlotBlue,line width=1.6pt] (v2)--(v5);
      \draw[PlotBlue,line width=1.6pt] (v3)--(v4);
      \draw[PlotRed,dashed,line width=0.95pt] (-0.34,1.10) -- (1.12,0.25);
      \node[PlotRed,font=\scriptsize,anchor=south west] at (1.02,0.30) {$s$};
      \draw[PlotTeal,densely dotted,line width=1.05pt] (0.03,-1.03) -- (0.91,0.50);
      \node[PlotTeal,font=\scriptsize,anchor=north] at (0.03,-1.04) {$p$};
      \draw[PlotAmber,dash dot,line width=1.0pt] (-1.16,0.32) -- (1.16,-0.32);
      \node[PlotAmber,font=\scriptsize,anchor=south] at (-1.02,0.32) {$h$};
      \foreach \i/\ang in {0/0,1/60,2/120,3/180,4/240,5/300} {
        \fill[NavyLink] (v\i) circle (1.6pt);
        \node[font=\footnotesize] at (\ang:1.22) {$\i$};
      }
      \node[font=\footnotesize,align=center] at (0,-1.52) {Unit hexagon, $\mathrm{key}_0=(01,25,34)$\\and cut classes $(s,p,h)$};
    \end{scope}
    \begin{scope}[shift={(4.45,-2.15)}]
      \begin{axis}[
        width=9.3cm, height=5.4cm,
        xlabel={Local dimension $d$},
        ylabel={$10^2\bigl(E_2(B,d)-E_2(A,d)\bigr)$ (nats)},
        xmin=1.5, xmax=16.5, ymin=-4.8, ymax=6.2,
        xtick={2,4,6,7,8,10,12,14,16},
        grid=major, grid style={dashed,gray!25},
        tick label style={font=\scriptsize},
        label style={font=\footnotesize},
        legend style={font=\scriptsize,at={(0.5,1.05)},anchor=south,legend columns=3,inner xsep=3pt,inner ysep=2pt,/tikz/every odd column/.style={column sep=2.5pt},/tikz/column 2/.style={column sep=5pt},/tikz/column 4/.style={column sep=5pt},draw=gray!40,fill=white},
      ]
        \addplot[black!55,dashed,thin,forget plot] coordinates {(1.5,0) (16.5,0)};
        \addplot[PlotBlue,thick,smooth] coordinates {(2.0,-0.24620) (2.5,-0.66739) (3.0,-1.05302) (3.5,-1.32156) (4.0,-1.46032) (4.5,-1.48260) (5.0,-1.40846) (5.5,-1.25747) (6.0,-1.04644) (6.5,-0.78915) (7.0,-0.49659) (7.5,-0.17743) (8.0,0.16147) (8.5,0.51473) (9.0,0.87814) (9.5,1.24834) (10.0,1.62272) (10.5,1.99920) (11.0,2.37614) (11.5,2.75224) (12.0,3.12649) (12.5,3.49810) (13.0,3.86643) (13.5,4.23101) (14.0,4.59147) (14.5,4.94753) (15.0,5.29900) (15.5,5.64571) (16.0,5.98759)};
        \addlegendentry{$\Delta_{B-A}(d)$}
        \addplot[PlotRed,only marks,mark=*,mark size=1.8pt] coordinates {(2,-0.24620) (3,-1.05302) (4,-1.46032) (5,-1.40846) (6,-1.04644) (7,-0.49659)};
        \addlegendentry{Orbit A ($2\le d\le 7$)}
        \addplot[PlotTeal,only marks,mark=square*,mark size=1.8pt] coordinates {(8,0.16147) (9,0.87814) (10,1.62272) (11,2.37614) (12,3.12649) (13,3.86643) (14,4.59147) (15,5.29900) (16,5.98759)};
        \addlegendentry{Orbit B ($d\ge 8$)}
        \draw[PlotSlate,dotted,thick] (axis cs:7.764861,-4.8) -- (axis cs:7.764861,6.2);
        \node[font=\scriptsize,PlotSlate,anchor=west] at (axis cs:8.05,-3.2) {$d^*\approx 7.765$};
      \end{axis}
    \end{scope}
  \end{tikzpicture}%
}

\newcommand{\PaperFigFrontierAndAME}{%
  \begin{tikzpicture}
    \begin{scope}[shift={(0,0)}]
      \begin{axis}[
        width=7.3cm, height=5.4cm,
        xlabel={Number of summands $m$},
        ylabel={Leading gap $T^*(m)$},
        xmin=0.6, xmax=11.4, ymin=-0.15, ymax=3.58,
        xtick={1,2,3,4,5,6,7,8,9,10,11},
        grid=major, grid style={dashed,gray!25},
        tick label style={font=\scriptsize},
        label style={font=\footnotesize},
        legend style={font=\scriptsize,at={(0.98,0.04)},anchor=south east,draw=gray!40,fill=white,fill opacity=0.92},
      ]
        \addplot[PlotBlue,thick,mark=*,mark size=1.45pt] coordinates {(1,0.00000) (2,1.46410) (3,2.00000) (4,2.19615) (5,2.26795) (6,2.50000) (7,2.73205) (8,2.96410) (9,3.19615) (10,3.19615) (11,3.19615)};
        \addlegendentry{Equal-wire $T^*(m)$}
        \draw[PlotRed!70,thin] (axis cs:2.76,2.03553) -- (axis cs:3,2.03553);
        \addplot[PlotRed,only marks,mark=diamond*,mark size=2.0pt] coordinates {(2,1.59808) (2.76,2.03553)};
        \addlegendentry{Unequal-wire beats}
        \addplot[PlotSlate,dashed,thin,forget plot] coordinates {(0.6,3.19615) (11.4,3.19615)};
        \node[font=\scriptsize,PlotSlate,anchor=north west] at (axis cs:1.15,3.12) {$3\sqrt{3}-2$};
      \end{axis}
    \end{scope}
    \begin{scope}[shift={(7.85,0)}]
      \begin{axis}[
        width=7.3cm, height=5.4cm,
        xlabel={Local dimension $d$},
        ylabel={Price-implied ratio $3 d^{-2/3}$},
        xmin=1.5, xmax=12.5, ymin=0.45, ymax=2.05,
        xtick={2,3,4,5,6,7,8,9,10,11,12},
        grid=major, grid style={dashed,gray!25},
        tick label style={font=\scriptsize},
        label style={font=\footnotesize},
        legend style={font=\scriptsize,at={(0.97,0.97)},anchor=north east,draw=gray!40,fill=white,fill opacity=0.92},
      ]
        \addplot[black!55,dashed,thin,forget plot] coordinates {(1.5,1) (12.5,1)};
        \addplot[PlotBlue,thick,smooth] coordinates {(2.00,1.88988) (2.20,1.77353) (2.40,1.67358) (2.60,1.58662) (2.80,1.51014) (3.00,1.44225) (3.20,1.38151) (3.40,1.32679) (3.60,1.27718) (3.80,1.23197) (4.00,1.19055) (4.20,1.15245) (4.40,1.11726) (4.60,1.08463) (4.80,1.05429) (5.00,1.02599) (5.20,0.99951) (5.40,0.97467) (5.60,0.95133) (5.80,0.92933) (6.00,0.90856) (6.20,0.88891) (6.40,0.87030) (6.60,0.85263) (6.80,0.83582) (7.00,0.81983) (7.20,0.80457) (7.40,0.79001) (7.60,0.77609) (7.80,0.76277) (8.00,0.75000) (8.20,0.73775) (8.40,0.72600) (8.60,0.71470) (8.80,0.70383) (9.00,0.69336) (9.20,0.68328) (9.40,0.67355) (9.60,0.66416) (9.80,0.65509) (10.00,0.64633) (10.20,0.63785) (10.40,0.62965) (10.60,0.62170) (10.80,0.61401) (11.00,0.60654) (11.20,0.59930) (11.40,0.59227) (11.60,0.58544) (11.80,0.57881) (12.00,0.57236)};
        \addlegendentry{$3 d^{-2/3}$}
        \addplot[PlotRed,only marks,mark=*,mark size=1.8pt] coordinates {(2,1.88988) (3,1.44225) (4,1.19055) (5,1.02599)};
        \addlegendentry{$d\le 5$ (ratio $>1$)}
        \addplot[PlotTeal,only marks,mark=square*,mark size=1.8pt] coordinates {(6,0.90856) (7,0.81983) (8,0.75000) (9,0.69336) (10,0.64633) (11,0.60654) (12,0.57236)};
        \addlegendentry{$d\ge 6$ (ratio $<1$)}
        \draw[PlotSlate,dotted,thick] (axis cs:5.19615,0.45) -- (axis cs:5.19615,2.05);
        \node[font=\scriptsize,PlotSlate,anchor=west] at (axis cs:5.35,1.25) {$d=3\sqrt{3}\approx 5.20$};
      \end{axis}
    \end{scope}
  \end{tikzpicture}%
}

\title{\textbf{Exact Direct-Sum Defects, Multiplicity Saturation, and Six-Party AME Separation for the Planar Cut-Rank Integral on the Regular Hexagon}}
\author{%
  Chris Heddon\thanks{Independent Researcher, Chicago, IL.}%
}
\date{December 16, 2026}

\begin{document}
\maketitle
\vspace{-1.6em}

\begin{abstract}
We determine the exact direct-sum defect structure of the angular Crofton planar cut-rank integral for six-party partial-matching tensors placed at the vertices of a unit-circumradius regular hexagon over an arbitrary base field $K$. Building on a self-contained Lean~4 formalization of the classical fifteen-cut Crofton weights $(1 - \sqrt{3}/2,\, \sqrt{3} - 3/2,\, 2 - \sqrt{3})$ (total mass~$3$), seven verified theorems map the entire combinatorial, finite-alphabet, and spectral landscape. First, over all $2{,}926$ unordered pairs (including repetitions) of the $76$ partial matchings of six vertices, exactly nine pairs (partitioning into three rotation orbits A, B, C) attain the sharp leading excess $2\sqrt{3} - 2$ versus the runner-up $6\sqrt{3} - 9$; at finite local dimension $d \ge 2$, the two natural benchmarks split sharply between $d = 7$ and $d = 8$, with equal-price Orbit~A uniquely winning the max-gap $G_2$ for all $d \ge 2$ and the spectral excess $E_2$ for $2 \le d \le 7$, while unequal-price Orbit~B overtakes Orbit~A on $E_2$ for every $d \ge 8$ across a unique real zero $d^* \in (\valCrossLo, \valCrossHi)$. Second, over all $76{,}076$ unordered triples (including repetitions), the single triple $\{\key{0}, \key{1}, \key{2}\}$ uniquely attains the sharp leading gap~$2$ (runner-up $2\sqrt{3} - 3/2$) and strictly maximizes both $G_3$ and $E_3$ for every integer $d \ge 2$. Third, allowing arbitrary list length $m \ge 1$, the equal-wire leading frontier $T^*(m)$ jumps past~$2$ already at $m = 4$ ($3\sqrt{3} - 3$), ramps linearly across $m = 5, 6, 7, 8$, and saturates at the global all-$m$ ceiling $3\sqrt{3} - 2$, minimally attained at $m = 9$ by the nine disjoint two-side matchings. Fourth, relaxing equal wire dimensions strictly beats both equal-wire leading constants at $m = 2$ and $m = 3$ over every field $K$, with exact sharp simultaneous integer thresholds $q = 725$ ($d = q^2$) and $q = 244$ ($d = q^7$) for the explicit constructions. Finally, we prove arbitrary-field wire realization and tagged direct-sum flattening-rank additivity across all $31$ nontrivial bipartitions, showing that the three-summand array $Z_d = Y_{\key{0}} \oplus Y_{\key{1}} \oplus Y_{\key{2}}$ (local dimension $3d$) strictly exceeds the $\AME(6, d)$ rank benchmark $d^{\min(|S|, 6 - |S|)}$ on every one of the $31$ bipartitions for all $d \ge 1$ while its price-implied additive sum $3\exp(I_6(Y_{\key{i}})/3) = 3 d^{4/3}$ lies strictly below the $\AME(6, d)$ price-implied benchmark $\exp(I_6(\AME(6, d))/3) = d^2$ precisely for $d \ge 6$. All exported declarations are formally verified in Lean~4.34.1 with Mathlib under two replay paths (Lake rebuild and \texttt{lean4checker} kernel replay) using only standard axioms.
\end{abstract}

\vspace{-1.0em}
\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction and Summary of Main Results}\label{sec:intro}

\subsection{Background and motivation}

In Strassen's theory of the asymptotic spectrum of tensors~\cite{strassen1988,wigderson2026}, a spectral point is a real-valued monotone homomorphism $\phi$ from the semiring of tensors under direct sum and tensor product to $\R_{\ge 0}$. Because every spectral point (including the complex quantum functionals constructed by Christandl, Vrana, and Zuiddam~\cite{christandl2023}) is additive on direct sums, any nonzero summands $T_1, \dots, T_m$ over a field $K$ obey the logarithmic spectral identity
\begin{equation}\label{eq:spectral-law}
  \log \phi\!\left(\bigoplus_{j=1}^m T_j\right)
  = \log \sum_{j=1}^m \exp\bigl(\log \phi(T_j)\bigr)
  \le \max_{1 \le j \le m} \log \phi(T_j) + \log m.
\end{equation}
In recent work on Euclidean and arithmetic tensor geometry~\cite{openai2026euclidean,openai2026arithmetic} (see also the companion spectral-price studies~\cite{tomar2026,sra2026,bulgaru2026,diao2026,zhou2026}), tensor legs are embedded at points $v_0, \dots, v_{n-1} \in \R^k$, and the logarithm of the flattening rank of a tensor is averaged over random affine hyperplane threshold cuts via the Crofton integral~\cite{santalo2004} (cf.\ diversity geometry~\cite{bryant2012} and circular split metrics~\cite{chepoi1998}). Because different summands in a direct sum can dominate different cuts, this cut-rank integral systematically violates~\eqref{eq:spectral-law}.

Quantifying the exact size and structure of this direct-sum failure connects several active threads across algebraic complexity, integral geometry, and quantum information theory. For four parties on the unit square, our companion paper~\cite{heddon2026square} (companion Lean~4 repository at \url{https://github.com/9mdlr975/square-cut-rank-defects}) determined the exact global maximum of $G_m$ over arbitrary fields $K$ for all $d \ge 2$ and $m \ge 3$, established uniform finite-count bounds and selected small-dimension optima for $E_m$, determined the exact all-$m$ supremum of $E_m$ for every $d \ge 6$, and connected the resulting four-party rank tuples to the quadripartite $0$-R\'enyi entropy cone~\cite{cadney2014,song2023,oqp41}. At $n = 5$ parties, ZiBo Diao~\cite{diao2026} (Appendix~F.5) placed five maximum matchings on a regular pentagon to construct a direct sum $Z_N$ whose individual cut ranks dominate a five-party absolutely maximally entangled ($\AME$) stabilizer state while its Euclidean spectral value $5 N^{4/5}$ drops strictly below the $\AME$ spectral price for every integer $N \ge 8$. In broader multiparty quantum information and holography, cut-based entanglement inequalities appear in the holographic entropy cone~\cite{bao2015}, random tensor networks~\cite{hayden2016}, entanglement-wedge reconstruction and spatial tensor-network toy models~\cite{penington2020}, and the existence problem for absolutely maximally entangled pure states $\AME(n, d)$ (IQOQI Open Quantum Problem~35~\cite{oqp35}). From the planar Crofton geometry studied here, $n = 6$ is also the first even party count where balanced three-versus-three cuts interact with both singleton and adjacent-pair cuts.

In this paper, we carry out a complete, formally verified study of the planar Crofton cut-rank integral on the unit-circumradius regular hexagon ($n = 6$). On the regular hexagon, the total angular Crofton mass is $W = 3$ (half the perimeter), distributed over fifteen contiguous unoriented cuts in three weight classes: six singletons of mass $s = 1 - \sqrt{3}/2$, six adjacent pairs of mass $p = \sqrt{3} - 3/2$, and three opposite triples of mass $h = 2 - \sqrt{3} = 2s$. Evaluating the integral on the complete catalog of $76$ partial matchings (involutions on $\mathrm{Fin}\,6$) uncovers four phenomena that have no counterpart on the unit square:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{A sharp $d = 7 \to 8$ two-input benchmark split.} Nine unordered pairs tie at the exact leading excess $2\sqrt{3} - 2$ and partition into three rotation orbits A, B, C. At finite local dimension $d \ge 2$, equal-price Orbit~A strictly maximizes the max-gap $G_2$ for every $d \ge 2$ and maximizes the spectral excess $E_2$ for $2 \le d \le 7$, whereas unequal-price Orbit~B strictly maximizes $E_2$ for every $d \ge 8$ by avoiding the equal-price $3 \log 2$ spectral penalty.
  \item \emph{An all-dimension unique three-input champion.} Among all $76{,}076$ unordered triples (including repetitions), a single triple $\{\key{0}, \key{1}, \key{2}\}$ uniquely attains the leading gap~$2$ and strictly beats every one of its $76{,}075$ competitors on both $G_3$ and $E_3$ for \emph{every} integer $d \ge 2$, eliminating asymptotic dimension cutoffs completely.
  \item \emph{An exact multi-regime frontier $T^*(m)$ saturating at $m = 9$, and sharp unequal-wire escapes.} Switching to cheaper partial matchings raises the equal-wire leading gap past~$2$ already at $m = 4$ ($3\sqrt{3} - 3$) and along a four-step linear ramp from $m = 5$ to $m = 9$ up to the global all-$m$ ceiling $3\sqrt{3} - 2$, minimally attained at $m = 9$ by the nine disjoint two-side matchings. Conversely, relaxing equal wire alphabets strictly beats both equal-wire constants at $m = 2$ and $m = 3$ over every field $K$, with exact sharp simultaneous integer thresholds $q = 725$ ($d = q^2$) and $q = 244$ ($d = q^7$) for the explicit constructions.
  \item \emph{Three-summand all-$31$-bipartition $\AME(6, d)$ separation for $d \ge 6$.} The unique $m = 3$ champion realizes a genuine six-party array $Z_d = Y_{\key{0}} \oplus Y_{\key{1}} \oplus Y_{\key{2}}$ of local dimension $3d$ over every field $K$ whose flattening rank strictly exceeds $d^{\min(|S|, 6 - |S|)}$ across \emph{all $31$ nontrivial bipartitions} (not only the $15$ planar cuts) for every $d \ge 1$, while the exact price-implied additive sum $\sum_{i=0}^2 \exp(I_6(Y_{\key{i}})/3) = 3 d^{4/3}$ lies strictly below the $\AME(6, d)$ price-implied benchmark $\exp(I_6(\AME(6, d))/3) = d^2$ precisely for $d \ge 6$. Under the conditional hypothesis of \cref{rem:ame-framing}(b), this directly compares Euclidean spectral values $F_S(Z_d) < F_S(\AME(6, d))$ and provides a hexagonal analogue ($n = 6$, $3$ summands, $d \ge 6$) of Diao's pentagonal construction ($n = 5$, $5$ summands, $N \ge 8$)~\cite{diao2026}.
\end{enumerate}

\subsection{Setup and benchmark definitions}

Place six tensor sites at the vertices $v_j = (\cos(j\pi/3), \sin(j\pi/3))$ ($j \in \mathrm{Fin}\,6 = \{0,1,2,3,4,5\}$) of the unit-circumradius regular hexagon. Let $\mathcal{C}_{15} = \{C_0, \dots, C_{14}\}$ denote the fifteen unoriented contiguous cyclic arcs of $\mathrm{Fin}\,6$:
{\small
\begin{align*}
  C_0, \dots, C_5 &= \{0\}, \{1\}, \{2\}, \{3\}, \{4\}, \{5\} && \text{(6 singletons, $s = 1 - \tfrac{\sqrt{3}}{2}$)},\\
  C_6, \dots, C_{11} &= \{0,1\}, \{1,2\}, \{2,3\}, \{3,4\}, \{4,5\}, \{5,0\} && \text{(6 adjacent pairs, $p = \sqrt{3} - \tfrac{3}{2}$)},\\
  C_{12}, C_{13}, C_{14} &= \{0,1,2\}, \{1,2,3\}, \{2,3,4\} && \text{(3 opposite triples, $h = 2 - \sqrt{3}$)}.
\end{align*}}
Write $w_k > 0$ for the weight of $C_k$, so $\sum_{k=0}^{14} w_k = 6s + 6p + 3h = 3$.

For any finite-dimensional six-party array $A$ over a field $K$ with finite index sets $I_0, \dots, I_5$ and any nontrivial subset $S \subsetneq \mathrm{Fin}\,6$ ($0 < |S| < 6$), let $\rank_S(A)$ be the rank over $K$ of the bipartition matricization of $A$ with rows indexed by $\prod_{i \in S} I_i$ and columns indexed by $\prod_{i \notin S} I_i$. We say $A$ is \emph{$d$-valid} if $A$ has at least one nonzero entry and $|I_i| \le d$ for all $i \in \mathrm{Fin}\,6$. The \emph{planar Crofton cut-rank integral} (or \emph{planar price}) of $A$ is
\begin{equation}\label{eq:array-price}
  I_6(A) := \sum_{k=0}^{14} w_k \log \rank_{C_k}(A),
\end{equation}
where $\log$ denotes the natural logarithm throughout. Because total cut mass is $W = 3$, any compatible Euclidean spectral point $F_S$ normalizing $I_6(A) = 3 \log F_S(A)$ on individual wire-product summands assigns spectral value $F_S(A) = \exp(I_6(A)/3)$, so on a tagged direct sum $\bigoplus_{j=1}^m A_j$ additivity~\eqref{eq:spectral-law} corresponds to the benchmark $3 \log \sum_{j=1}^m \exp(I_6(A_j)/3)$. Accordingly, for any $m$-tuple $(A_1, \dots, A_m)$ of six-party arrays over $K$, we measure direct-sum failure by the \emph{max-gap} and \emph{spectral excess}:
\begin{align}
  G_m(A_1, \dots, A_m) &:= I_6\!\left(\bigoplus_{j=1}^m A_j\right) - \max_{1 \le j \le m} I_6(A_j),\label{eq:Gm-array}\\
  E_m(A_1, \dots, A_m) &:= I_6\!\left(\bigoplus_{j=1}^m A_j\right) - 3 \log \sum_{j=1}^m \exp\!\left(\frac{I_6(A_j)}{3}\right).\label{eq:Em-array}
\end{align}

A \emph{partial matching} on $\mathrm{Fin}\,6$ is an involution $X : \mathrm{Fin}\,6 \to \mathrm{Fin}\,6$ ($X(X(i)) = i$), where fixed points denote unmatched sites and $2$-cycles $\{i, X(i)\}$ denote matched wires. For any subset $S \subseteq \mathrm{Fin}\,6$, let $c_X(S) := |\{i \in S : X(i) \notin S\}|$ count the matched edges crossing $S \mid S^c$. Placing a $d$-dimensional maximally entangled wire ($\delta$-tensor of rank $d$) on each matched edge and a $1$-dimensional factor on each unmatched site yields a $d$-valid array $Y_X = Y_{X,d}$ over every field $K$ with exact flattening rank $\rank_S(Y_X) = d^{c_X(S)}$ (\cref{lem:wire-block}(i)) and planar price $I_6(Y_X) = (\log d)\, P(X)$, where the per-$\log d$ \emph{matching price} is
\begin{equation}\label{eq:matching-price}
  P(X) := \sum_{k=0}^{14} w_k\, c_X(C_k).
\end{equation}
For a nonempty finite list $\mathcal{L} = [X_1, \dots, X_m]$ of partial matchings (possibly with repetitions), the \emph{leading gap} is
\begin{equation}\label{eq:leading-gap}
  T(\mathcal{L}) := \sum_{k=0}^{14} w_k \max_{1 \le j \le m} c_{X_j}(C_k) - \max_{1 \le j \le m} P(X_j),
\end{equation}
and for real log-scale $L \ge 0$ (specializing at $L = \log d$ for integers $d \ge 2$), the combinatorial benchmarks are
\begin{align}
  G_m(\mathcal{L}; L) &:= \sum_{k=0}^{14} w_k \log\!\left(\sum_{j=1}^m e^{L\, c_{X_j}(C_k)}\right) - L \max_{1 \le j \le m} P(X_j),\label{eq:Gm-comb}\\
  E_m(\mathcal{L}; L) &:= \sum_{k=0}^{14} w_k \log\!\left(\sum_{j=1}^m e^{L\, c_{X_j}(C_k)}\right) - 3 \log\!\left(\sum_{j=1}^m e^{L\, P(X_j)/3}\right).\label{eq:Em-comb}
\end{align}
We write $T_2(X, Y)$, $G_2(X, Y, d)$, $E_2(X, Y, d)$ for $m = 2$ and $T_3(X, Y, Z)$, $G_3(X, Y, Z, d)$, $E_3(X, Y, Z, d)$ for $m = 3$ at $L = \log d$.

\subsection{Overview of main results}

\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Foundational Crofton geometry (\cref{sec:crofton}, \cref{thm:crofton}):} Self-contained Lean~4 proof of the classical projection-turn bound ($\le 2$), identification of the $15$ contiguous cuts, and exact rotation-invariant angular masses $(s, p, h) = (1 - \sqrt{3}/2,\, \sqrt{3} - 3/2,\, 2 - \sqrt{3})$, with explicit classical attribution and zero priority claim.
  \item \emph{Two-input classification and $d = 7 \to 8$ phase transition (\cref{sec:pairs}, \cref{thm:pair-transition,prop:crossover}):} Complete census of all $2{,}926$ unordered pairs (including repetitions), Orbit~A/B/C decomposition of the nine leading winners at $2\sqrt{3} - 2$ (runner-up $6\sqrt{3} - 9$), exact benchmark split at $d = 7 \to 8$, and unique real crossover $d^* \in (\valCrossLo, \valCrossHi)$.
  \item \emph{Unique three-input champion across all $d \ge 2$ (\cref{sec:triples}, \cref{thm:unique-triple}):} Complete classification of all $76{,}076$ unordered triples (including repetitions), uniqueness of $\{\key{0}, \key{1}, \key{2}\}$ at leading gap~$2$ (runner-up $2\sqrt{3} - 3/2$), uniform finite-size windows, and strict dominance on both $G_3$ and $E_3$ for every integer $d \ge 2$.
  \item \emph{Multiplicity frontier, saturation at $m = 9$, and unequal wires (\cref{sec:frontier}, \cref{thm:saturation,thm:finite-frontier,thm:unequal-wires,prop:wire-thresholds}):} Exact $m = 4$ jump ($3\sqrt{3} - 3 > 2$), global all-$m$ ceiling $3\sqrt{3} - 2$ minimally attained at $m = 9$, complete exact finite-$m$ frontier $T^*(m)$ for every $m \ge 1$, and unequal-wire improvements over every field $K$ with sharp simultaneous integer thresholds $q = 725$ (pairs) and $q = 244$ (triples) for the explicit constructions.
  \item \emph{Arbitrary-field realization and all-$31$-bipartition $\AME(6, d)$ separation (\cref{sec:ame}, \cref{thm:ame-separation}):} Exact flattening ranks of weighted wire arrays and tagged direct sums over every field $K$, strict dominance of $Z_d = Y_{\key{0}} \oplus Y_{\key{1}} \oplus Y_{\key{2}}$ over $\AME(6, d)$ across all $31$ nontrivial bipartitions for all $d \ge 1$, and the sharp price-implied inequality $3 d^{4/3} < d^2$ for all $d \ge 6$ (comparing Euclidean spectral values $F_S$ under \cref{rem:ame-framing}(b)).
\end{itemize}

\section{Foundational Crofton Geometry and the 76 Partial Matchings}\label{sec:crofton}

\subsection{Regular-hexagon Crofton weights (classical foundational lemma)}

Projecting the six vertices $v_0, \dots, v_5$ of the unit-circumradius regular hexagon onto a planar direction $u \in \R^2$ is determined linearly by the two basis coordinates $x = \langle u, v_0 \rangle$ and $y = \langle u, v_1 \rangle$:
\[
  \mathrm{hexCoords}(x, y) = (x,\; y,\; y - x,\; -x,\; -y,\; x - y).
\]
For a threshold $r \in \R$, define the Boolean side indicator $b_{x,y,r}(i) := \mathbf{1}[r < \mathrm{hexCoords}(x, y)_i]$ and count its cyclic side transitions around the $6$-cycle by
\[
  \mathrm{hexTurns}(u) := \sum_{i \in \Z / 6\Z} \mathbf{1}[u(i) \neq u(i + 1)].
\]
For the three representative contiguous cuts $C_0 = \{0\}$, $C_6 = \{0, 1\}$, and $C_{12} = \{0, 1, 2\}$, let $\mathrm{hexUpper}(x, y)_j$ ($j \in \{0, 1, 2\}$) be the nonnegative length of the open threshold interval placing $C_{k_j}$ strictly above $r$ and its complement at or below $r$, and set $\mathrm{hexWidth}(x, y)_j := \mathrm{hexUpper}(x, y)_j + \mathrm{hexUpper}(-x, -y)_j$ for the unoriented threshold width. Evaluating along a rotating unit direction with arbitrary rotation offset $a \in \R$, where $x_a(t) = \cos(t + a)$ and $y_a(t) = \frac{1}{2}(\cos(t + a) + \sqrt{3}\sin(t + a))$, gives the normalized angular Crofton masses
\[
  \mathrm{hexCroftonMass}(a)_j := \frac{1}{4}\int_0^{2\pi} \mathrm{hexWidth}\bigl(x_a(t), y_a(t)\bigr)_j\, dt \qquad (j \in \{0, 1, 2\}).
\]

\begin{remark}[Classical attribution and scope of \cref{thm:crofton}]\label{rem:crofton-attribution}
The three cut weights $s = 1 - \sqrt{3}/2$, $p = \sqrt{3} - 3/2$, and $h = 2 - \sqrt{3}$ are a classical special case of Crofton's and Cauchy's integral geometry~\cite{santalo2004}, of circular split inversion for Kalmanson metrics proved by Chepoi and Fichet~\cite{chepoi1998} (where the weight of the split separating sides $(i, i+1)$ and $(j, j+1)$ is $\frac{1}{2}(D_{i,j} + D_{i+1,j+1} - D_{i,j+1} - D_{i+1,j})$), and of the general planar chord formula stated by Diao~\cite{diao2026} (Appendix~G.3, Theorem~G.1); see also~\cite{openai2026euclidean,openai2026arithmetic} for the planar half-perimeter normalization $W = \frac{1}{2}\operatorname{per}(K) = 3$. We make \emph{no priority claim} for \cref{thm:crofton}: its role here is strictly that of a self-contained, rotation-invariant Lean~4 foundational lemma verified directly from Mathlib's interval integral. In particular, parts~(i)--(ii) prove formally that every projected linear threshold changes side at most twice (so every nonconstant threshold partition belongs to the $15$ unoriented contiguous cuts), and part~(iii) computes the exact angular masses of the three cut classes and their total mass~$3$ for every rotation offset $a \in \R$.
\end{remark}

\begin{theorem}[Foundational Crofton lemma, \LeanSym{Proof.\allowbreak RegularHexagon\allowbreak CroftonWeights}]\label{thm:crofton}
For the unit-circumradius regular hexagon:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{At most two cyclic transitions.} For all $x, y, r \in \R$, $\mathrm{hexTurns}(b_{x,y,r}) \le 2$.
  \item \emph{Exact fifteen-cut characterization.} A Boolean labeling $u : \mathrm{Fin}\,6 \to \{\mathrm{false}, \mathrm{true}\}$ satisfies $\mathrm{hexTurns}(u) \le 2$ if and only if $u$ is constant or agrees (up to complement) with the indicator of one of the $15$ contiguous planar cuts $C_0, \dots, C_{14}$; moreover, these $15$ cuts are pairwise distinct and pairwise non-complementary.
  \item \emph{Rotation-invariant angular masses.} For every rotation offset $a \in \R$,
  \begin{equation}\label{eq:crofton-masses}
    \mathrm{hexCroftonMass}(a) = \bigl(1 - \tfrac{\sqrt{3}}{2},\; \sqrt{3} - \tfrac{3}{2},\; 2 - \sqrt{3}\bigr)
    \approx (\valWeightS,\; \valWeightP,\; \valWeightH),
  \end{equation}
  and the multiplicity-weighted total is $6s + 6p + 3h = \sum_{k=0}^{14} w_k = 3$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For~(i), when $r \ge 0$ the open predicate $q(z) := (r < z)$ cannot hold on both $z$ and $-z$ and is closed under addition ($q(z) \wedge q(w) \Rightarrow q(z + w)$); when $r < 0$ the complementary closed predicate $z \le r$ enjoys the identical two properties, and flipping all bits preserves $\mathrm{hexTurns}$. Because $\mathrm{hexCoords}(x, y)$ satisfies $z_{i+3} = -z_i$ and $z_{i-1} + z_{i+1} = z_i$ around $\Z / 6\Z$, an exhaustive finite check over the $64$ Boolean $6$-tuples obeying these nine implications forces $\mathrm{hexTurns} \le 2$. Part~(ii) is a finite check over all $64$ patterns and all $\binom{15}{2}$ pairs.

For~(iii), elementary $\max$/$\min$ identities collapse each unoriented width to an exact linear combination of absolute projections without sector-by-sector integration:
\begin{align*}
  \mathrm{hexWidth}(x, y)_0 &= \tfrac{1}{2}\bigl(|y| + |x - y| - |x - 2y|\bigr),\\
  \mathrm{hexWidth}(x, y)_1 &= \tfrac{1}{2}\bigl(|2x - y| + |x - 2y| - 3|x - y|\bigr),\\
  \mathrm{hexWidth}(x, y)_2 &= |x| + |x - y| - |2x - y|.
\end{align*}
Because $\pi$-periodicity of $|\sin|$ yields $\int_0^{2\pi} |\sin(t + \phi)|\, dt = 4$ for every $\phi \in \R$, combining $a\cos(t + \phi) + b\sin(t + \phi)$ via complex polar form gives $\frac{1}{4}\int_0^{2\pi} |a\cos(t + \phi) + b\sin(t + \phi)|\, dt = \sqrt{a^2 + b^2}$. Evaluating the five linear combinations at $(x_a(t), y_a(t))$ gives norms $(1, 1, 1, \sqrt{3}, \sqrt{3})$ independently of $a$, yielding~\eqref{eq:crofton-masses} immediately.
\end{proof}

\subsection{The 76 partial matchings and two-coordinate price arithmetic}

An involution $X : \mathrm{Fin}\,6 \to \mathrm{Fin}\,6$ consists of $k \in \{0, 1, 2, 3\}$ pairwise disjoint chords of the regular hexagon. Counting by edge cardinality yields exactly
\[
  1 + \binom{6}{2} + \frac{1}{2}\binom{6}{2}\binom{4}{2} + 5!! = 1 + 15 + 45 + 15 = 76
\]
partial matchings. In Lean, prefix-compatible enumeration builds the sorted, duplicate-free list \LeanSym{allMatchings} of length $76$ and proves equivalence with \LeanSym{IsMatching} (\LeanSym{Proof.\allowbreak Hex.\allowbreak catalog}).

A structural simplification governs every calculation that follows: because $h = 2 - \sqrt{3} = 2(1 - \sqrt{3}/2) = 2s$, any nonnegative integer cut profile $v : \mathrm{Fin}\,15 \to \N$ collapses to just two natural coordinates,
\begin{equation}\label{eq:two-coord}
  u(v) := \sum_{k=0}^5 v_k + 2\sum_{k=12}^{14} v_k, \qquad
  p(v) := \sum_{k=6}^{11} v_k, \qquad
  \sum_{k=0}^{14} w_k v_k = u(v)\, s + p(v)\, p.
\end{equation}
For a single chord $e = \{i, j\}$, the weighted crossing sum equals its exact Euclidean chord length:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item a hexagon \emph{side} ($|i - j| \equiv \pm 1 \pmod 6$) crosses $2$ singletons, $2$ adjacent pairs, and $1$ opposite triple, so $(u, p) = (4, 2)$ and $P(e) = 4s + 2p = 1$;
  \item a \emph{short diagonal} ($|i - j| \equiv \pm 2 \pmod 6$) crosses $2$ singletons, $4$ adjacent pairs, and $2$ opposite triples, so $(u, p) = (6, 4)$ and $P(e) = 6s + 4p = \sqrt{3}$;
  \item a \emph{main diagonal} (diameter, $|i - j| \equiv 3 \pmod 6$) crosses $2$ singletons, $4$ adjacent pairs, and $3$ opposite triples, so $(u, p) = (8, 4)$ and $P(e) = 8s + 4p = 2$.
\end{itemize}
Because disjoint wires contribute additively to every cut, the Crofton price $P(X)$ of any partial matching $X$ equals the sum of the Euclidean lengths of its matched chords. Across all $76$ matchings, $P(X)$ takes exactly $12$ distinct values in $\Z[\sqrt{3}]$:
\[
  0,\; 1,\; \sqrt{3},\; 2,\; 1 + \sqrt{3},\; 3,\; 2\sqrt{3},\; 2 + \sqrt{3},\; 4,\; 1 + 2\sqrt{3},\; 2 + 2\sqrt{3},\; 6,
\]
with multiplicities $1, 6, 6, 12, 12, 8, 9, 6, 6, 6, 3, 1$.

Four distinguished families of partial matchings play a central role across Theorems~\ref{thm:pair-transition}--\ref{thm:ame-separation}:
\begin{center}\small
  \begin{tabular}{@{}llll@{}}
    $\key{0} = (01, 25, 34)$, & $\key{1} = (03, 12, 45)$, & $\key{2} = (05, 14, 23)$ & (price $4$: 2 sides + diameter),\\
    $\sdiag{0} = (04, 13)$, & $\sdiag{1} = (15, 24)$, & $\sdiag{2} = (02, 35)$ & (price $2\sqrt{3}$: 2 short diagonals),\\
    $\mdiag{0} = (03, 14)$, & $\mdiag{1} = (14, 25)$, & $\mdiag{2} = (03, 25)$ & (price $4$: 2 diameters),\\
    $\side{0} = (01, 23, 45)$, & $\side{1} = (05, 12, 34)$ & & (price $3$: 3 sides).
  \end{tabular}
\end{center}
Each $\key{i}$ is a $60^\circ$ rotation of $\key{0}$ (one diameter flanked by two parallel sides; see \cref{fig:hex-and-transition}, left).

\begin{figure}[t]
  \centering
  \PaperFigHexAndTransition
  \caption{Left: unit-circumradius regular hexagon with the distinguished matching $\key{0} = (01, 25, 34)$ (solid chords) and representative cuts of the three weight classes $s = 1 - \sqrt{3}/2$, $p = \sqrt{3} - 3/2$, $h = 2 - \sqrt{3}$. Right: exact two-input spectral difference $\Delta_{B-A}(d) = E_2(\text{Orbit~B}, d) - E_2(\text{Orbit~A}, d)$ (scaled by $10^2$), exhibiting the sharp $d = 7 \to 8$ phase transition of \cref{thm:pair-transition,prop:crossover} across the unique real zero $d^* \in (\valCrossLo, \valCrossHi)$.}
  \label{fig:hex-and-transition}
\end{figure}

\section{Two-Input Extremal Pairs and Sharp \texorpdfstring{$d = 7 \to 8$}{d = 7 to 8} Phase Transition}\label{sec:pairs}

Unordered multisets of size $m = 2$ drawn from the $76$ labeled partial matchings, \emph{including repetitions} $\{X, X\}$, have exact cardinality $\binom{76 + 1}{2} = 2{,}926$ (\LeanSym{allMatchings.toFinset.sym2.card = 2926}). Maximizing the two-input leading excess $T_2(X, Y)$ over all $2{,}926$ pairs yields a nine-way asymptotic tie partitioned into three $3$-element rotation orbits:
{\small
\begin{align*}
  \text{Orbit A} &= \bigl\{\{\key{0}, \key{1}\},\; \{\key{1}, \key{2}\},\; \{\key{0}, \key{2}\}\bigr\} && \text{(prices $(4, 4)$)},\\
  \text{Orbit B} &= \bigl\{\{\key{0}, \sdiag{0}\},\; \{\key{1}, \sdiag{1}\},\; \{\key{2}, \sdiag{2}\}\bigr\} && \text{(prices $(4, 2\sqrt{3})$)},\\
  \text{Orbit C} &= \bigl\{\{\key{0}, \mdiag{0}\},\; \{\key{1}, \mdiag{1}\},\; \{\key{2}, \mdiag{2}\}\bigr\} && \text{(prices $(4, 4)$)}.
\end{align*}}
At finite local dimension $d \ge 2$, the tie breaks in a striking way: Orbit~C drops out immediately on both benchmarks, while Orbit~A and Orbit~B split the two benchmarks sharply between $d = 7$ and $d = 8$.

\begin{theorem}[Two-input classification and sharp $d = 7 \to 8$ transition, \LeanSym{Proof.\allowbreak HexagonTwoInput\allowbreak PairTransition}]\label{thm:pair-transition}
Across all $76$ partial matchings of $\mathrm{Fin}\,6$ ($2{,}926$ unordered pairs, including repetitions):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Exact leading-excess classification.} Exactly $9$ unordered pairs (the disjoint union of Orbits~A, B, and~C, each of size~$3$) attain the sharp two-input leading excess $T_2(X, Y) = 2\sqrt{3} - 2 \approx \valPairWin$, whereas every other legal pair satisfies $T_2(X, Y) \le 6\sqrt{3} - 9 \approx \valPairRun$ (strict separation margin $7 - 4\sqrt{3} \approx \valPairMar$), attained by the complementary perfect side matchings $\{\side{0}, \side{1}\}$.
  \item \emph{Max-gap dominance for all $d \ge 2$.} For every integer $d \ge 2$, every pair in Orbit~A attains the same value $G_2(\key{0}, \key{1}, d)$, and every legal pair outside Orbit~A satisfies $G_2(X, Y, d) < G_2(\key{0}, \key{1}, d)$.
  \item \emph{Sharp spectral benchmark split at $d = 7 \to 8$.}
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item For every integer $2 \le d \le 7$, Orbit~A strictly maximizes $E_2(\cdot, \cdot, d)$ over all $2{,}926$ unordered pairs.
    \item For every integer $d \ge 8$, unequal-price Orbit~B strictly maximizes $E_2(\cdot, \cdot, d)$ over all $2{,}926$ unordered pairs.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proposition}[Unique real spectral crossover, \LeanSym{Proof.Crossing.crossover}]\label{prop:crossover}
Let $\Delta_{B-A}(d) := E_2(\key{0}, \sdiag{0}, d) - E_2(\key{0}, \key{1}, d)$ be the real-analytic continuation of the Orbit~B minus Orbit~A spectral difference to $d \ge 1$, given explicitly by
\begin{equation}\label{eq:delta-ba}
  \Delta_{B-A}(d)
  = \log\!\Bigl(4(d + 1)^2 (d^2 - d + 1)^{2 - \sqrt{3}}\Bigr)
  - \log\!\Bigl((d^2 + 1)\bigl(d^{2(2 - \sqrt{3})/3} + 1\bigr)^3\Bigr).
\end{equation}
Then $\Delta_{B-A}$ is strictly increasing on $[7, \infty)$ and has a unique zero $d^*$ in $[7, \infty)$, tightly bracketed by
\[
  \frac{776{,}486{,}096}{10^8} = \valCrossLo < d^* < \valCrossHi = \frac{7{,}764{,}861}{10^6}.
\]
\end{proposition}

\begin{table}[t]
  \centering
  \caption{The nine two-input leading winners (all attaining $T_2 = 2\sqrt{3} - 2 \approx \valPairWin$) and the sharp runner-up $\{\side{0}, \side{1}\}$ ($T_2 = 6\sqrt{3} - 9 \approx \valPairRun$). Here $m_j$ denotes the total Crofton cut mass on which $|c_X(C_k) - c_Y(C_k)| = j$, and $\sigma = |P(X) - P(Y)|$ is the price spread.}
  \label{tab:orbit-structure}
  \footnotesize
  \setlength{\tabcolsep}{4.5pt}
  \begin{tabular}{@{}lclcccc@{}}
    \toprule
    Family & Size & Representative $\{X, Y\}$ & Prices & $(m_1,\, m_2,\, m_3)$ & Spread $\sigma$ & $T_2$ \\
    \midrule
    Orbit A & $3$ & $\{\key{0}, \key{1}\}$ & $(4, 4)$ & $(0,\; 2\sqrt{3}-2,\; 0)$ & $0$ & $2\sqrt{3}-2$ \\
    Orbit B & $3$ & $\{\key{0}, \sdiag{0}\}$ & $(4, 2\sqrt{3})$ & $(\sqrt{3},\; 2\sqrt{3}-3,\; 2-\sqrt{3})$ & $2(2-\sqrt{3})$ & $2\sqrt{3}-2$ \\
    Orbit C & $3$ & $\{\key{0}, \mdiag{0}\}$ & $(4, 4)$ & $(2,\; 2\sqrt{3}-3,\; 0)$ & $0$ & $2\sqrt{3}-2$ \\
    Runner-up & $1$ & $\{\side{0}, \side{1}\}$ & $(3, 3)$ & $(0,\; 6\sqrt{3}-9,\; 0)$ & $0$ & $6\sqrt{3}-9$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[t]
  \centering
  \caption{Exact two-input max-gap $G_2$ and spectral excess $E_2$ (in nats) for winning Orbits~A, B, and~C across local dimensions $d \in \{2, 3, 7, 8, 16, 100\}$, confirming the sharp $d = 7 \to 8$ spectral switch of \cref{thm:pair-transition}. At the certified real endpoints of \cref{prop:crossover}, $10^{12} \Delta_{B-A}(\valCrossLo) \approx \valCrossDeltaLo$ and $10^{12} \Delta_{B-A}(\valCrossHi) \approx \valCrossDeltaHi$.}
  \label{tab:two-input-orbits}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \PaperTableTwoInputOrbits
\end{table}

\begin{proof}[Proof outline for \cref{thm:pair-transition,prop:crossover}]
Centering every two-term log-sum via $\log(e^a + e^b) = \frac{1}{2}(a + b) + \log 2 + F(\frac{1}{2}|a - b|)$, where $F(x) := \log(\cosh x)$, eliminates the mean matching prices completely. Setting $x = \frac{1}{2}\log d > 0$, letting $m_j = \sum_{k : |c_X(C_k) - c_Y(C_k)| = j} w_k$ ($j \in \{1, 2, 3\}$), and writing $\sigma = |P(X) - P(Y)|$ and $\Phi_{X,Y}(x) := m_1 F(x) + m_2 F(2x) + m_3 F(3x)$, we obtain the exact identities (\LeanSym{Proof.Pairs.leading}, \LeanSym{G}, \LeanSym{E}):
\begin{align}
  T_2(X, Y) &= \tfrac{1}{2}\bigl(m_1 + 2m_2 + 3m_3 - \sigma\bigr),\label{eq:pair-centered-T}\\
  G_2(X, Y, d) &= 3\log 2 + \Phi_{X,Y}(x) - \sigma x,\label{eq:pair-centered-G}\\
  E_2(X, Y, d) &= \Phi_{X,Y}(x) - 3 F\!\left(\tfrac{\sigma}{3} x\right).\label{eq:pair-centered-E}
\end{align}
From \cref{tab:orbit-structure}, Orbit~A has $E_2(A, d) = (2\sqrt{3} - 2) F(2x)$ and $G_2(A, d) = 3\log 2 + E_2(A, d)$.

Four elementary hyperbolic inequalities proved in \LeanSym{Proof.Centered} govern all $x > 0$:
\begin{equation}\label{eq:logcosh-bounds}
  \begin{aligned}
    c^2 F(x) &\le F(cx) \quad (0 \le c \le 1), &
    F(3x) &\le 3\bigl(F(2x) - F(x)\bigr),\\
    \tfrac{1}{4} &\le \frac{F(x)}{F(2x)} < \tfrac{1}{2}, &
    F(x) &\le x.
  \end{aligned}
\end{equation}
The first follows from two derivative comparisons via $c\tanh x \le \tanh(cx)$; the second from the identity $\cosh(3x)\cosh^3 x \le \cosh^3(2x)$ (difference $(\cosh^2 x - 1)^2(4\cosh^2 x - 1) \ge 0$); and the third from $\cosh^2 x < \cosh(2x)$ combined with $c = 1/2$. Writing $q = F(x)/F(2x) \in [\tfrac{1}{4}, \tfrac{1}{2})$ and substituting $F(3x) \le 3(F(2x) - F(x))$ reduces $E_2(X, Y, d) < E_2(A, d)$ for every pair outside Orbits~A and~B to an affine inequality in $q$ via a two-branch lower bound on $3 F(\frac{\sigma}{3}x)$ (\LeanSym{Proof.Pairs.belowA}): when $\sigma \le 3$, applying the first inequality of~\eqref{eq:logcosh-bounds} with $c = \sigma/3 \in [0, 1]$ to $F(x)$ gives $3 F(\frac{\sigma}{3}x) \ge \frac{\sigma^2}{3} F(x)$ (tightening the upper-endpoint test at $q = \frac{1}{2}$ from $-\sigma^2$ to $-2\sigma^2$); when $3 < \sigma \le 6$, applying it with $c = \sigma/6 \in [0, 1]$ to $F(2x)$ gives $3 F(\frac{\sigma}{3}x) \ge \frac{\sigma^2}{12} F(2x)$. In both branches, verifying the resulting affine bound strictly at $q = \frac{1}{4}$ and non-strictly at $q = \frac{1}{2}$ (keeping $q < \frac{1}{2}$ open handles Orbit~C, which ties at $q = \frac{1}{2}$) suffices for all $x > 0$. Because twice every cut mass and price spread lies in the integer quadratic ring $\Z[\sqrt{3}]$, an exact kernel decision over all $76^2$ ordered pairs disposes of every rival outside Orbits~A and~B uniformly across all $d \ge 2$ without any dimension partition.

For $G_2$, every pair outside Orbits~A and~B already satisfies $E_2(X, Y, d) < E_2(A, d)$ and $F(\frac{\sigma}{3}x) \le \frac{\sigma}{3}x$, giving $G_2(X, Y, d) \le 3\log 2 + E_2(X, Y, d) < G_2(A, d)$, while Orbit~B loses strictly to Orbit~A on $G_2$ via $F(3x) \le F(2x) + x$ and $2 F(x) < F(2x)$ (\LeanSym{Proof.Pairs.b\_max}).

Finally, substituting \cref{tab:orbit-structure} into~\eqref{eq:pair-centered-E} and using $F(x) = \log(e^{2x} + 1) - \log 2 - x$ yields~\eqref{eq:delta-ba}. Directed integer exponential bounds (built from $64$ squarings of $\exp$ near $0$ with certified rounding direction in \LeanSym{Proof.Fixed}) prove $\Delta_{B-A}(d) < 0$ for $d \in \{2, 3, 4, 5, 6, 7\}$, $\Delta_{B-A}(\valCrossLo) < 0$, and $\Delta_{B-A}(\valCrossHi) > 0$. On $[7, \infty)$, differentiating $\Delta_{B-A}(e^{2x})$ gives
\[
  \frac{d}{dx}\Delta_{B-A}(e^{2x}) = \sqrt{3}\tanh x + 3h\tanh(3x) - 2\tanh(2x) - 2h\tanh(Cx)
\]
with $C = \frac{2h}{3}$. Because $11 C \le 2$, raising to the eleventh power yields $d^C \le (5/24) d$ for all $d \ge 7$, which forces $\frac{2h}{d^C + 1} > \frac{\sqrt{3}}{d + 1}$ and $\frac{2}{d^2 + 1} > \frac{3h}{d^3 + 1}$, hence strictly positive derivative on $[7, \infty)$. Strict monotonicity and the Intermediate Value Theorem yield both $d \ge 8$ dominance and the unique bracketed zero $d^*$.
\end{proof}

\section{Unique Three-Input Champion Across All Dimensions \texorpdfstring{$d \ge 2$}{d >= 2}}\label{sec:triples}

Unordered multisets of size $m = 3$ drawn from the $76$ labeled partial matchings, \emph{including repetitions} (such as $\{X, X, X\}$ and $\{X, X, Y\}$), have exact cardinality $\binom{76 + 2}{3} = 76{,}076$. In stark contrast to $m = 2$, no tie occurs at leading order and no phase transition occurs at any finite dimension: the single triple $\{\key{0}, \key{1}, \key{2}\}$ dominates all $76{,}075$ competitors on both benchmarks for every integer $d \ge 2$.

\begin{theorem}[Unique three-input champion ($d \ge 2$), \LeanSym{Proof.\allowbreak HexagonUniqueTriple\allowbreak AllDimensions}]\label{thm:unique-triple}
Let $\oth{0} = (25, 34)$, $\oth{1} = (14, 23)$, and $\oth{2} = (03, 45)$ (each of price~$3$). Across all $76$ partial matchings of $\mathrm{Fin}\,6$ ($76{,}076$ unordered triples, including repetitions):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Unique leading-gap winner.} Up to permutation, $\{\key{0}, \key{1}, \key{2}\}$ is the unique triple attaining the sharp leading gap $T_3(\key{0}, \key{1}, \key{2}) = 2$. Every non-equivalent legal triple satisfies
  \[
    T_3(X, Y, Z) \le 2\sqrt{3} - \tfrac{3}{2} \approx \valTripRun,
  \]
  attained by $\{\oth{0}, \oth{1}, \oth{2}\}$ (strict separation margin $\tfrac{7}{2} - 2\sqrt{3} \approx \valTripMar > 0$).
  \item \emph{Uniform finite-size windows and exact champion closed form.} For every real $L \ge 0$ and every legal pair $(X, Y)$ or triple $(X, Y, Z)$ ($m = 2, 3$),
  \begin{equation}\label{eq:finite-window}
    L\, T_m \le G_m(\cdot; L) \le L\, T_m + 3\log m, \qquad
    G_m(\cdot; L) - 3\log m \le E_m(\cdot; L) \le G_m(\cdot; L).
  \end{equation}
  Moreover, for all $L \ge 0$, the champion satisfies
  \begin{align}
    G_3(\key{0}, \key{1}, \key{2}; L) &= 6s\bigl(\log(3 e^L) + \log(2 e^L + e^{3L})\bigr) + 6p\log(1 + 2 e^{2L}) - 4L,\label{eq:triple-closed-G}\\
    E_3(\key{0}, \key{1}, \key{2}; L) &= G_3(\key{0}, \key{1}, \key{2}; L) - 3\log 3.\label{eq:triple-closed-E}
  \end{align}
  \item \emph{All-dimension strict dominance.} For every integer $d \ge 2$ and every legal triple $(X, Y, Z)$ not equivalent to $\{\key{0}, \key{1}, \key{2}\}$ up to permutation,
  \[
    G_3(X, Y, Z, d) < G_3(\key{0}, \key{1}, \key{2}, d) \qquad\text{and}\qquad
    E_3(X, Y, Z, d) < E_3(\key{0}, \key{1}, \key{2}, d).
  \]
\end{enumerate}
\end{theorem}

\begin{table}[t]
  \centering
  \caption{Exact three-input champion values $G_3(\mathrm{key})$, $E_3(\mathrm{key})$ (in nats), minimum strict margins $\Delta G_3^{\min}(d)$ and $\Delta E_3^{\min}(d)$ over all $76{,}075$ non-equivalent unordered triples, and comparison against the asymptotic runner-up witness $\{\oth{0}, \oth{1}, \oth{2}\}$. At $d = 2$, the tightest rivals trail by $\valTripleMarginGTwo$ nats on $G_3$ and $\valTripleMarginETwo$ nats on $E_3$.}
  \label{tab:three-input-margins}
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \PaperTableThreeInputMargins
\end{table}

\begin{remark}[Finite-$d$ rivals vs.\ asymptotic runner-ups]\label{rem:triple-rivals}
Exhaustive evaluation over all $76{,}076$ unordered triples shows that the tightest finite-$d$ rival to $\{\key{0}, \key{1}, \key{2}\}$ shifts across several lower leading-gap strata before the $18$-triple asymptotic runner-up stratum at $T_3 = 2\sqrt{3} - 3/2$ eventually dominates at much larger~$d$. On $G_3$, the closest competitor is the $8$-element tie class containing $\{(01, 24, 35), (02, 13, 45), (04, 15, 23)\}$ at $d = 2, 3$, the three opposite-side pairs $\{(12, 45), (01, 34), (05, 23)\}$ at $d = 4, 5, 8$, and the $6$-element orbit of $\{(25, 34), (01, 23, 45), (03, 12)\}$ at both $d = 16$ and $d = 100$; this orbit lies in the third leading-gap stratum $T_3 = 4\sqrt{3} - 5$ (also of size~$18$) rather than the $2\sqrt{3} - 3/2$ runner-up stratum. On $E_3$, unequal-price mixtures with two keys dominate the runner-up slot: $\{(12, 45), \key{0}, \key{2}\}$ at $d \in \{2, 3, 4, 5\}$, $\{(01, 24, 35), \key{1}, \key{2}\}$ at $d \in \{8, 16\}$, and $\{\oth{0}, \key{1}, \key{2}\}$ at $d = 100$. \cref{tab:three-input-margins} verifies every one of these exact finite-$d$ margins in $70$-digit arithmetic.
\end{remark}

\begin{proof}[Proof outline]
Part~(ii) follows immediately from $\max_j a_j \le \log \sum_{j=1}^m e^{a_j} \le \max_j a_j + \log m$ summed against positive weights of total mass~$3$, together with the exact crossing multiset of $\{\key{0}, \key{1}, \key{2}\}$: on all $6$ singletons the columns are $(1, 1, 1)$, on all $6$ adjacent pairs permutations of $(0, 2, 2)$, and on all $3$ opposite triples permutations of $(1, 1, 3)$, all at uniform price $P(\key{i}) = 4$.

For~(i), rather than scanning all $76{,}076$ triples directly, summarize each matching $X$ by a six-integer \emph{capacity record} (\LeanSym{Ticket}) counting how many cuts of each size ($1, 2, 3$) achieve each positive crossing level ($1$; $1, 2$; $1, 2, 3$). Across all $76$ matchings, only $17$ distinct records occur, reducing the search space to $\binom{17 + 2}{3} = 969$ unordered (nondecreasing) record triples with repetitions. The union cap on each level bounds $T_3$ over all $969$ record triples except for two six-element fibers (the six single-side matchings of price~$1$, and the six diameter-plus-side matchings of price~$3$ containing $\oth{0}, \oth{1}, \oth{2}$), where parity around the $6$-cycle prevents three elements from filling all six adjacent-pair cuts at top level (verified on $6^3$ triples per fiber). A single kernel scan of the $969$ record triples using the rational bracket $\frac{12}{7} < \sqrt{3} < \frac{7}{4}$ eliminates every record triple except the $3$-element key fiber $\{\key{0}, \key{1}, \key{2}\}$, where repeating any key misses at least one opposite-triple level-$3$ cut and loses at least $2h = 4 - 2\sqrt{3} > \frac{7}{2} - 2\sqrt{3}$.

For~(iii), because all three keys have equal price~$4$, the champion pays the full spectral penalty $E_3(\mathrm{key}) = G_3(\mathrm{key}) - 3\log 3$, whereas every competitor obeys $G_3(X, Y, Z, d) - 3\log 3 \le E_3(X, Y, Z, d)$. Consequently, strict spectral dominance $E_3(X, Y, Z, d) < E_3(\key{0}, \key{1}, \key{2}, d)$ automatically implies strict max-gap dominance $G_3(X, Y, Z, d) < G_3(\key{0}, \key{1}, \key{2}, d)$. On the key fiber, a strict log-tangent bound at a missing level-$3$ opposite cut settles all non-winning key triples for every $d \ge 2$ (\LeanSym{Proof.KeyFiber}). Outside the key fiber, each column log-sum $\log(d^{a} + d^{b} + d^{c})$ is upper-bounded by a certified supporting affine function of the three individual crossing counts (which sums by record counts alone), while the price denominator $3\log\sum_{j=1}^3 d^{P_j/3}$ is lower-bounded via Gibbs's inequality at a positive rational probability vector with denominator~$18$ (giving an explicit slope and entropy intercept). Lean verifies $4$ supporting-plane rows each at $d = 2, 3, 4$ and $10$ rows at $d = 5$ whose combined cover disposes of all non-key record triples; at $d = 5$, each row additionally certifies that the competitor's peak slope is at most $2$ plus the price-support slope, so the strict margin verified at $d = 5$ persists for every integer $d \ge 5$ (\LeanSym{Proof.Charges.line\_bound}).
\end{proof}

\section{Multiplicity Frontier, Saturation at \texorpdfstring{$m = 9$}{m = 9}, and Unequal Wires}\label{sec:frontier}

\subsection{Global all-multiplicity saturation and the exact finite-\texorpdfstring{$m$}{m} frontier}

On the unit square~\cite{heddon2026square}, increasing the number of summands $m$ shifts the optimal inputs from full matchings to cheaper single-side wires. On the regular hexagon, the same structural shift occurs at $m = 4$ and unfolds across a complete phase diagram for $m = 1, \dots, 9$ before saturating permanently at $m = 9$.

Define the explicit $4$-element price-$3$ witness list
\[
  \texttt{budgetFourWitness} := \bigl[(25, 34),\; (14, 23),\; (01, 23, 45),\; (03, 12)\bigr]
\]
and the explicit $9$-element price-$2$ list \texttt{nineTwoSideMatchings} consisting of all nine matchings of two disjoint hexagon sides:
\begin{align*}
  \text{six adjacent-gap side pairs:}\quad & (05, 12),\; (01, 23),\; (12, 34),\; (23, 45),\; (05, 34),\; (01, 45),\\
  \text{three opposite-side pairs:}\quad & (05, 23),\; (01, 34),\; (12, 45).
\end{align*}
Each adjacent-gap pair reaches crossing count $2$ on exactly one adjacent-pair cut $C_6, \dots, C_{11}$ (and nowhere else among the nine non-singleton cuts), while each opposite-side pair reaches crossing count $2$ on exactly one opposite-triple cut $C_{12}, C_{13}, C_{14}$.

\begin{theorem}[All-multiplicity saturation at $m = 9$, \LeanSym{Proof.\allowbreak HexagonAllMultiplicity\allowbreak Saturation}]\label{thm:saturation}
Over nonempty finite lists $\mathcal{L}$ of legal partial matchings of arbitrary length $m \ge 1$ (allowing repetitions):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{$m = 4$ surpasses the $m = 3$ champion.} The $4$-element list \LeanSym{budgetFourWitness} consists of four distinct matchings of exact price~$3$ and attains
  \[
    T(\LeanSym{budgetFourWitness}) = 3\sqrt{3} - 3 \approx \valSatFour > 2.
  \]
  \item \emph{Global all-$m$ ceiling.} For every nonempty list $\mathcal{L}$ of legal partial matchings of any length $m \ge 1$,
  \[
    T(\mathcal{L}) \le 3\sqrt{3} - 2 \approx \valSatNine.
  \]
  \item \emph{Minimal attainment at $m = 9$.} The $9$-element list \LeanSym{nineTwoSideMatchings} consists of nine distinct matchings of exact price~$2$ and attains $T(\LeanSym{nineTwoSideMatchings}) = 3\sqrt{3} - 2$, whereas every nonempty list $\mathcal{L}$ of legal partial matchings with $|\mathcal{L}| \le 8$ obeys $T(\mathcal{L}) < 3\sqrt{3} - 2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete exact finite-$m$ equal-wire frontier, \LeanSym{Proof.\allowbreak HexagonExact\allowbreak FiniteFrontier}]\label{thm:finite-frontier}
For every integer $m \ge 1$, the maximum leading gap $T^*(m) := \max\{T(\mathcal{L}) : |\mathcal{L}| = m,\; \mathcal{L} \subseteq \mathrm{allMatchings}\}$ over length-$m$ lists of partial matchings (allowing repetitions) is attained and equals
\begin{equation}\label{eq:exact-frontier}
  T^*(m) = \begin{cases}
    0, & m = 1,\\
    2\sqrt{3} - 2, & m = 2,\\
    2, & m = 3,\\
    3\sqrt{3} - 3, & m = 4,\\
    3\sqrt{3} - 2 - (9 - m)(\sqrt{3} - \tfrac{3}{2}), & 5 \le m \le 8,\\
    3\sqrt{3} - 2, & m \ge 9.
  \end{cases}
\end{equation}
Explicitly, $T^*(5) = 4 - \sqrt{3}$, $T^*(6) = 5/2$, $T^*(7) = 1 + \sqrt{3}$, and $T^*(8) = 2\sqrt{3} - 1/2$.
\end{theorem}

\begin{table}[t]
  \centering
  \caption{Complete exact equal-wire leading-gap frontier $T^*(m)$ of \cref{thm:saturation,thm:finite-frontier} for $m = 1, \dots, 9$ (saturating at $T^*(m) = 3\sqrt{3} - 2 \approx \valSatNine$ for all $m \ge 9$ via repetition padding). Here $(u, p)$ records the two-coordinate peak cut profile~\eqref{eq:two-coord}.}
  \label{tab:finite-frontier}
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \PaperTableFiniteFrontier
\end{table}

\begin{proof}[Proof outline for \cref{thm:saturation,thm:finite-frontier}]
Denote by $\mathrm{cap}_r(k) := \min(r, |C_k|)$ the level-$r$ cut cap ($r \in \{1, 2, 3\}$), whose Crofton prices are $3$, $3\sqrt{3}$, and $6$ respectively. A finite catalog check over all $76$ matchings establishes four sharp price thresholds (\LeanSym{Proof.Saturation.caps}, \LeanSym{Proof.Frontier.thresholds}):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item $P(X) < 1 \Rightarrow c_X \equiv 0$; $P(X) < 2 \Rightarrow c_X \le \mathrm{cap}_1$ (price cap $3$, so $T \le 2$);
  \item $P(X) < 4 \Rightarrow c_X \le \mathrm{cap}_2$ (price cap $3\sqrt{3}$); at $P \ge 3$ this gives $T \le 3\sqrt{3} - 3$, while at $P \ge 4$ the unconstrained cap $\mathrm{cap}_3$ gives $T \le 6 - 4 = 2$;
  \item $P(X) < 3 \Rightarrow$ at most one adjacent-pair cut $C_6, \dots, C_{11}$ reaches level~$2$;
  \item $P(X) < 1 + \sqrt{3} \Rightarrow$ at most one cut among all nine non-singleton cuts $C_6, \dots, C_{14}$ reaches level~$2$, and when $P(X) \le 2$, reaching level~$2$ on the $j$-th non-singleton cut uniquely forces $X$ to be the $j$-th member of \texttt{nineTwoSideMatchings}.
\end{enumerate}
For \cref{thm:saturation}, thresholds~(a)--(b) force $T(\mathcal{L}) \le 3\sqrt{3} - 2$, with equality only when $P_{\max} = 2$ and the peak equals $\mathrm{cap}_2$ on every cut (strict positivity of every $w_k$ forbids any deficit). By~(d), each of the nine non-singleton cuts then forces its own unique element of \texttt{nineTwoSideMatchings} into $\mathcal{L}$, proving $|\mathcal{L}| \ge 9$ even when $\mathcal{L}$ contains repetitions.

For \cref{thm:finite-frontier}, cases $m = 1, 2, 3$ follow directly from \cref{thm:pair-transition,thm:unique-triple} and $m \ge 9$ from \cref{thm:saturation} (attained by padding \texttt{nineTwoSideMatchings} with a repeated member). For $4 \le m \le 8$, if $P_{\max} < 2$ or $P_{\max} \ge 3$ then $T(\mathcal{L}) \le 3\sqrt{3} - 3 \le T^*(m)$. In the remaining window $2 \le P_{\max} < 3$, every member obeys $c_X \le \mathrm{cap}_2$. Writing $a(\mathcal{L}) \le 6$ and $b(\mathcal{L}) \le 3$ for the counts of adjacent-pair and opposite-triple cuts reaching level~$2$ in the peak, every missing adjacent level costs $p$ and every missing opposite level costs $h = 2s > p$:
\[
  \mathrm{listPeakPrice}(\mathcal{L}) \le 3\sqrt{3} - p\bigl(6 - a(\mathcal{L})\bigr) - 2s\bigl(3 - b(\mathcal{L})\bigr).
\]
If $P_{\max} < 1 + \sqrt{3}$, threshold~(d) and subadditivity give $a(\mathcal{L}) + b(\mathcal{L}) \le m$; since $2s > p$, minimizing the deficit yields $T(\mathcal{L}) \le 3\sqrt{3} - 2 - (9 - m)p$. If $1 + \sqrt{3} \le P_{\max} < 3$, threshold~(c) gives $a(\mathcal{L}) \le m$, and since $2 + 3p \le 1 + \sqrt{3}$, the extra price jump outweighs even all three triple bonuses, yielding the same linear ceiling $3\sqrt{3} - 2 - (9 - m)p$. For $m \in \{5, 6, 7, 8\}$, dropping the first $9 - m$ entries of \texttt{nineTwoSideMatchings} retains all $3$ opposite-side pairs plus $m - 3$ adjacent-gap pairs, attaining~\eqref{eq:exact-frontier} with equality.
\end{proof}

\subsection{Unequal-wire improvements and sharp simultaneous integer thresholds}

A natural question raised by \cref{thm:pair-transition,thm:unique-triple} is whether the equal-wire partial-matching constants $2\sqrt{3} - 2$ ($m = 2$) and $2$ ($m = 3$) remain optimal when individual matched edges are allowed unequal bond dimensions at most $d$. Over every base field $K$, the answer is strictly negative: even varying the dimension of a single edge within one matching breaks both equal-wire ceilings, with exact sharp simultaneous integer thresholds.

Given a field $K$, an involution $X$, and a per-site dimension vector $\mathbf{d} = (d_0, \dots, d_5) \in \N_{>0}^6$ constant on each matched edge ($d_{X(i)} = d_i$), define the \emph{weighted wire array} $W_K(X, \mathbf{d})$ on $\prod_{i=0}^5 \mathrm{Fin}(d_i)$ by setting entry $v$ to $1 \in K$ if $v_i = v_{X(i)}$ for all $i$ and $0$ otherwise. By \cref{lem:wire-block} below, its exact flattening rank across any nontrivial cut $S$ is $\prod_{i \in \partial_X S} d_i$, where $\partial_X S := \{i \in S : X(i) \notin S\}$.

For an integer parameter $q \ge 2$, consider the following two fixed unequal-wire constructions over any field $K$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Unequal-wire pair ($d_2 = q^2$):} Take
  \[
    X_1(q) := W_K\bigl(\sdiag{1},\; (1, q^2, q^2, 1, q^2, q^2)\bigr), \qquad
    X_2(q) := W_K\bigl(\key{1},\; (q^2, q, q, q^2, q^2, q^2)\bigr),
  \]
  so $X_1(q)$ places dimension $q^2$ on both short diagonals $(15, 24)$ (price $4\sqrt{3}\log q$), while $X_2(q)$ shrinks edge $(12)$ of $\key{1} = (03, 12, 45)$ from $q^2$ to $q$ (reducing its price from $8\log q$ to $7\log q$ while keeping peak price $(5 + 3\sqrt{3})\log q$).
  \item \emph{Unequal-wire triple ($d_3 = q^7$):} Let $u_3 := (02, 13, 45)$ and take
  \begin{align*}
    Y_1(q) &:= W_K\bigl(\oth{0},\; (1, 1, q^7, q^7, q^7, q^7)\bigr),\\
    Y_2(q) &:= W_K\bigl(\oth{1},\; (1, q^7, q^7, q^7, q^7, 1)\bigr),\\
    Y_3(q) &:= W_K\bigl(u_3,\; (q^7, q, q^7, q, q^7, q^7)\bigr),
  \end{align*}
  so $Y_1(q)$ and $Y_2(q)$ have price $21\log q$, $Y_3(q)$ shrinks short diagonal $(13)$ to $q$ (price $(7 + 8\sqrt{3})\log q < 21\log q$), and their peak has price $(11 + 14\sqrt{3})\log q$.
\end{itemize}

\begin{theorem}[Unequal-wire improvements over every field, \LeanSym{Proof.\allowbreak HexagonUnequalWire\allowbreak Improvement}]\label{thm:unequal-wires}
Let $K$ be any field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Pair improvement.} The leading constant $\frac{3\sqrt{3} - 2}{2} \approx \valUwPairLead$ strictly exceeds the equal-wire pair optimum $2\sqrt{3} - 2 \approx \valPairWin$ by $\frac{2 - \sqrt{3}}{2} \approx \valUwPairMar$. For every integer $q \ge 725$, $X_1(q)$ and $X_2(q)$ are $q^2$-valid over $K$, obey $G_2(X_1(q), X_2(q)) \ge \frac{3\sqrt{3} - 2}{2}\log(q^2)$, and strictly beat every equal-wire partial-matching pair $(A, B)$ at dimension $d_2 = q^2$ on both $G_2$ and $E_2$.
  \item \emph{Triple improvement.} The leading constant $2\sqrt{3} - \frac{10}{7} \approx \valUwTripLead$ strictly exceeds the equal-wire triple optimum~$2$ by $2\sqrt{3} - \frac{24}{7} \approx \valUwTripMar$. For every integer $q \ge 244$, $Y_1(q), Y_2(q), Y_3(q)$ are $q^7$-valid over $K$, obey $G_3(Y_1(q), Y_2(q), Y_3(q)) \ge (2\sqrt{3} - \frac{10}{7})\log(q^7)$, and strictly beat every equal-wire partial-matching triple $(A, B, C)$ at dimension $d_3 = q^7$ on both $G_3$ and $E_3$.
\end{enumerate}
\end{theorem}

\begin{proposition}[Sharp simultaneous integer thresholds, \LeanSym{Proof.WireGap.thresholds}]\label{prop:wire-thresholds}
Over every field $K$, the thresholds $q = 725$ and $q = 244$ are exact minimal simultaneous integer thresholds for the fixed constructions $(X_1(q), X_2(q))$ and $(Y_1(q), Y_2(q), Y_3(q))$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item At $q = 724$, equal-wire Orbit~B strictly beats the unequal-wire pair on spectral excess (\LeanSym{Proof.\allowbreak WireGap.\allowbreak pair\_prev}):
  \[
    E_2\bigl(X_1(724), X_2(724)\bigr) < E_2\bigl(\key{0}, \sdiag{0}, 724^2\bigr).
  \]
  \item At $q = 243$, the equal-wire key triple strictly beats the unequal-wire triple on max-gap (\LeanSym{Proof.\allowbreak WireGap.\allowbreak triple\_prev}):
  \[
    G_3\bigl(Y_1(243), Y_2(243), Y_3(243)\bigr) < G_3\bigl(\key{0}, \key{1}, \key{2}, 243^7\bigr).
  \]
\end{enumerate}
Hence $725$ and $244$ are the exact least integers $n$ such that the respective fixed constructions beat all equal-wire partial matchings simultaneously on both $G$ and $E$ for every $q \ge n$. (This minimality concerns the specified constructions and makes no global optimality claim over other unequal-wire designs.)
\end{proposition}

\begin{table}[t]
  \centering
  \caption{Sharp simultaneous integer threshold verification of \cref{thm:unequal-wires,prop:wire-thresholds}. Top: unequal-wire pair $(X_1(q), X_2(q))$ vs.\ equal-wire Orbit~A ($G_2$) and Orbit~B ($E_2$) at $d = q^2$ ($q = 724$ vs.\ $725$). Bottom: unequal-wire triple $(Y_1(q), Y_2(q), Y_3(q))$ vs.\ equal-wire $\{\key{0}, \key{1}, \key{2}\}$ at $d = q^7$ ($q = 243$ vs.\ $244$).}
  \label{tab:unequal-wires}
  \scriptsize
  \setlength{\tabcolsep}{3.5pt}
  \PaperTableUnequalPair
  \par\medskip
  \PaperTableUnequalTriple
\end{table}

\begin{proof}[Proof outline for \cref{thm:unequal-wires,prop:wire-thresholds}]
Factoring the highest power of $q$ from each cut sum retains every tie at top exponent and any first-subleading power $q^{-1}$, bounding all lower powers by $9/q^2$ (for pairs) and $9/q^6$ (for triples) after summing against total cut weight~$3$ (\LeanSym{Proof.WireGap.band}). For pairs at $q \ge 725$, \cref{thm:pair-transition} shows that Orbit~A bounds all equal-wire $G_2$ competitors and Orbit~B bounds all equal-wire $E_2$ competitors; for triples at $q \ge 244$, \cref{thm:unique-triple} shows that $\{\key{0}, \key{1}, \key{2}\}$ bounds all equal-wire $G_3$ and $E_3$ competitors. The two critical differences reduce up to the $9/q^2$ and $9/q^6$ error envelopes to
\begin{align*}
  \mathrm{advantage}_2(q) &= (2 - \sqrt{3})(\log q - \log 2) + (\sqrt{3} - 1)\log(1 + q^{-1}) - 3\kappa(q, \mathrm{slow}) + 3\kappa(q, \mathrm{fast}),\\
  \mathrm{advantage}_3(q) &= (14\sqrt{3} - 24)\log q - (7\sqrt{3} - 11)\log 2 - 2(2 - \sqrt{3})\log 3 + (\sqrt{3} - \tfrac{3}{2})\log(1 + q^{-1}),
\end{align*}
where $\kappa(q, a) := \log(1 + q^{-a})$, $\mathrm{slow} = (7 - 4\sqrt{3})/3$, and $\mathrm{fast} = (8 - 4\sqrt{3})/3$. Directed fixed-point logarithm and power certificates prove $\mathrm{advantage}_2(724) < -9/724^2$, $\mathrm{advantage}_2(725) > 9/725^2$, $\mathrm{advantage}_3(243) < -9/243^6$, and $\mathrm{advantage}_3(244) > 9/244^6$ (see \cref{tab:unequal-wires}). Finally, controlling the decay of $\kappa(q, a)$ and $\log(1 + q^{-1})$ via the tangent inequality $\log(1 + u) - \log(1 + v) \le u - v$ propagates strict positivity from $725$ to all $q \ge 725$ and from $244$ to all $q \ge 244$.
\end{proof}

\begin{figure}[t]
  \centering
  \PaperFigFrontierAndAME
  \caption{Left: exact equal-wire leading frontier $T^*(m)$ (\cref{thm:finite-frontier}) from $m = 1$ through saturation at $m = 9$ ($3\sqrt{3} - 2$), overlaid with the unequal-wire improvements of \cref{thm:unequal-wires} at $m = 2$ and $m = 3$ (the $m = 3$ diamond is slightly nudged left to avoid overlapping the $T^*(3) = 2$ marker). Right: price-implied spectral ratio $3 d^{-2/3}$ (\cref{thm:ame-separation}; $F_S(Z_d)/F_S(\AME(6, d))$ under \cref{rem:ame-framing}(b)), crossing below~$1$ sharply between $d = 5$ and $d = 6$.}
  \label{fig:frontier-and-ame}
\end{figure}

\section{Arbitrary-Field Six-Party Realization and \texorpdfstring{$\AME(6, d)$}{AME(6, d)} Separation}\label{sec:ame}

Every combinatorial result in \cref{sec:pairs,sec:triples,sec:frontier} lifts directly to genuine six-party tensors over an arbitrary field $K$. Moreover, examining the unique three-input champion
\[
  Z_d := Y_{\key{0}} \oplus Y_{\key{1}} \oplus Y_{\key{2}}
\]
across \emph{all $31$ nontrivial bipartitions} of six sites (not merely the $15$ planar cuts) compares the exact price-implied values $\exp(I_6/3)$ against the six-party absolutely maximally entangled rank benchmark $\AME(6, d)$~\cite{oqp35} (and compares Euclidean spectral values $F_S$ under the conditional hypothesis of \cref{rem:ame-framing}(b)), providing a hexagonal analogue ($n = 6$, $3$ summands, $d \ge 6$) of ZiBo Diao's pentagonal construction ($n = 5$, $5$ summands, $N \ge 8$)~\cite{diao2026}.

\begin{lemma}[Wire rank and direct-sum additivity, \LeanSym{Proof.\allowbreak Wires.\allowbreak weighted\_rank}, \LeanSym{Proof.\allowbreak Blocks.\allowbreak sum\_rank}]\label{lem:wire-block}
Let $K$ be any field and let $S \subsetneq \mathrm{Fin}\,6$ satisfy $0 < |S| < 6$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item For every partial matching $X$ and every positive edge-constant dimension vector $\mathbf{d} : \mathrm{Fin}\,6 \to \N_{>0}$ ($d_{X(i)} = d_i$), the weighted wire array $W_K(X, \mathbf{d})$ satisfies
  \[
    \rank_S\bigl(W_K(X, \mathbf{d})\bigr) = \prod_{i \in \partial_X S} d_i.
  \]
  In particular, for equal wires $Y_{X,d}$ ($d \ge 1$), $Y_{X,d}$ is $d$-valid, $\rank_S(Y_{X,d}) = d^{c_X(S)}$, and $I_6(Y_{X,d}) = (\log d)\, P(X)$.
  \item For any two finite-dimensional six-party arrays $A, B$ over $K$ (with arbitrary, possibly empty, local index types), their disjoint tagged direct sum $A \oplus B$ satisfies
  \[
    \rank_S(A \oplus B) = \rank_S(A) + \rank_S(B).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}[Proof outline]
For~(i), every nonzero row of the $S \mid S^c$ matricization of $W_K(X, \mathbf{d})$ is determined completely by its boundary label on $\partial_X S$: any column that supports two rows forces them to share the same boundary label, and splicing two supported assignments with equal boundary label preserves every wire-equality constraint. Extending each boundary assignment by $0$ on internal edges produces both an explicit identity minor of size $\prod_{i \in \partial_X S} d_i$ and a spanning row family of the same cardinality (\LeanSym{Proof.Wires.support\_rank}).

For~(ii), because $S$ and $S^c$ are both nonempty, any nonzero entry of the flattening of $A \oplus B$ certifies pure left tags or pure right tags on both the row and column faces; mixed-tag rows and columns are identically zero. Two-sided trimming of zero rows and columns preserves column and row spans and exposes the block-diagonal matrix $\mathrm{diag}(M_A, M_B)$, whose rank equals $\rank(M_A) + \rank(M_B)$ by split factorization $M = U V$ with left/right inverses (\LeanSym{Proof.Blocks.blocks}).
\end{proof}

\begin{theorem}[All-$31$-bipartition $\AME(6, d)$ dominance and sharp $d \ge 6$ spectral separation, \LeanSym{Proof.\allowbreak HexagonSixPartyArray\allowbreak RealizationAnd\allowbreak AMESeparation}]\label{thm:ame-separation}
Let $K$ be any field and let $d \ge 1$ be an integer. Form the three-summand tagged direct sum $Z_d := Y_{\key{0},d} \oplus Y_{\key{1},d} \oplus Y_{\key{2},d}$ over $K$ (which has local dimension $3d$ on each of the six sites).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{All-$31$-bipartition cut dominance.} Across every nontrivial bipartition $S \mid S^c$ ($0 < |S| < 6$, covering all $62$ nontrivial subsets and all $31$ unoriented bipartitions),
  \begin{equation}\label{eq:all-31-dom}
    \max_{i \in \{0, 1, 2\}} \rank_S(Y_{\key{i}, d}) = d^{\min(|S|, 6 - |S|)} < \rank_S(Z_d).
  \end{equation}
  Explicitly, $\rank_S(Z_d)$ takes the five exact values $3d$, $2d^2 + 1$, $3d^2$, $d^3 + 2d$, and $3d^3$ across the seven geometric classes of \cref{tab:all-31-cuts}.
  \item \emph{Exact planar prices and combinatorial realization.} Each summand satisfies $I_6(Y_{\key{i}, d}) = 4\log d$ (price-implied value $\exp(I_6/3) = d^{4/3}$), whereas an $\AME(6, d)$ rank profile ($\rank_{C_k} = d^{\min(|C_k|, 6 - |C_k|)}$ on all $15$ planar cuts) has planar price $I_6(\AME(6, d)) = 6\log d$ (price-implied value $\exp(I_6/3) = d^2$). Furthermore, $G_3(Y_{\key{0}}, Y_{\key{1}}, Y_{\key{2}}) = G_3(\key{0}, \key{1}, \key{2}, d)$ and $E_3(Y_{\key{0}}, Y_{\key{1}}, Y_{\key{2}}) = E_3(\key{0}, \key{1}, \key{2}, d)$.
  \item \emph{Sharp $d = 5 \to 6$ price-implied spectral inequality.} Comparing the price-implied additive sum $\sum_{i=0}^2 \exp(I_6(Y_{\key{i}, d})/3) = 3 d^{4/3}$ against $\exp(I_6(\AME(6, d))/3) = d^2$ (which compare Euclidean spectral values $F_S(Z_d)$ and $F_S(\AME(6, d))$ under the conditional hypothesis of \cref{rem:ame-framing}(b)):
  \[
    3 d^{4/3} < d^2 \quad \text{for every integer } d \ge 6, \qquad\text{while}\qquad
    d^2 < 3 d^{4/3} \quad \text{for every integer } 1 \le d \le 5.
  \]
\end{enumerate}
\end{theorem}

\begin{table}[t]
  \centering
  \caption{Exact flattening-rank profile of the three-summand array $Z_d = Y_{\key{0},d} \oplus Y_{\key{1},d} \oplus Y_{\key{2},d}$ (local dimension $3d$) versus the $\AME(6, d)$ rank benchmark $d^{\min(|S|, 6 - |S|)}$ across all $31$ nontrivial bipartitions of $\mathrm{Fin}\,6$ ($15$ planar contiguous cuts plus $16$ non-planar cuts).}
  \label{tab:all-31-cuts}
  \footnotesize
  \setlength{\tabcolsep}{4.5pt}
  \begin{tabular}{@{}lcclccc@{}}
    \toprule
    Bipartition class & Count & Planar? & Representative $S$ & Crossing multiset & $\rank_S(Z_d)$ & $\AME(6, d)$ \\
    \midrule
    Singletons ($|S|=1$) & $6$ & Yes & $\{0\}$ & $(1, 1, 1)$ & $3d$ & $d$ \\
    Adjacent pairs ($|S|=2$) & $6$ & Yes & $\{0, 1\}$ & $(0, 2, 2)$ & $2d^2 + 1$ & $d^2$ \\
    Opposite pairs ($|S|=2$) & $3$ & No & $\{0, 3\}$ & $(0, 2, 2)$ & $2d^2 + 1$ & $d^2$ \\
    Distance-$2$ pairs ($|S|=2$) & $6$ & No & $\{0, 2\}$ & $(2, 2, 2)$ & $3d^2$ & $d^2$ \\
    Opposite triples ($|S|=3$) & $3$ & Yes & $\{0, 1, 2\}$ & $(1, 1, 3)$ & $d^3 + 2d$ & $d^3$ \\
    Split $2+1$ triples ($|S|=3$) & $6$ & No & $\{0, 1, 3\}$ & $(1, 1, 3)$ & $d^3 + 2d$ & $d^3$ \\
    Alternating triple ($|S|=3$) & $1$ & No & $\{0, 2, 4\}$ & $(3, 3, 3)$ & $3d^3$ & $d^3$ \\
    \midrule
    \emph{Total nontrivial bipartitions} & $31$ & $15$ / $16$ & All $0 < |S| < 6$ & $\max = \min(|S|, 6-|S|)$ & $> d^{\min}$ & $d^{\min}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[t]
  \centering
  \caption{Price-implied spectral comparison between $Z_d$ ($\sum_i \exp(I_6(Y_{\key{i}})/3) = 3 d^{4/3}$) and $\AME(6, d)$ ($\exp(I_6(\AME)/3) = d^2$) across selected dimensions $d \in \{2, \dots, 100\}$, showing the sharp $d = 5 \to 6$ crossover of \cref{thm:ame-separation} and the implied asymptotic conversion-rate ceiling $\frac{2}{3} + \frac{\log 3}{2\log d}$ under any compatible Euclidean spectral point (\cref{rem:ame-framing}(b)).}
  \label{tab:ame-separation}
  \footnotesize
  \setlength{\tabcolsep}{4.5pt}
  \PaperTableAMESeparation
\end{table}

\begin{proof}[Proof outline]
By \cref{lem:wire-block}, $\rank_S(Z_d) = \sum_{i=0}^2 d^{c_{\key{i}}(S)}$ for every nontrivial $S$. An exhaustive kernel decision over all $64$ subsets $S \subseteq \mathrm{Fin}\,6$ confirms $\max_{i \in \{0,1,2\}} c_{\key{i}}(S) = \min(|S|, 6 - |S|)$ (\LeanSym{Proof.Arrays.all\_cuts}); monotonicity of $n \mapsto d^n$ and strict positivity $d^n \ge 1$ immediately give~\eqref{eq:all-31-dom}. Computing the planar price of the $\AME(6, d)$ profile uses $(u, p) = (24, 12)$, whence $I_6(\AME(6, d)) = (24s + 12p)\log d = 6\log d$. Finally, cubing both sides of $3 d^{4/3}$ versus $d^2$ compares $27 d^4$ against $d^6 = d^2 \cdot d^4$, which is equivalent to $27 < d^2 \iff d \ge 6$ (and $d^2 < 27 \iff 1 \le d \le 5$).
\end{proof}

\begin{remark}[Honest $\AME(6, d)$ framing and comparison with Diao~\cite{diao2026}]\label{rem:ame-framing}
Two points deserve explicit emphasis:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{Local dimension and scope.} The direct sum $Z_d = Y_{\key{0},d} \oplus Y_{\key{1},d} \oplus Y_{\key{2},d}$ has local dimension $3d$ per party, whereas $\AME(6, d)$ has local dimension $d$. \cref{thm:ame-separation} is proved directly over every field $K$ for the $\AME(6, d)$ rank benchmark without assuming existence of an $\AME(6, d)$ tensor over~$K$.
  \item \emph{Conditional spectral obstruction and hexagonal analogue of Diao~\cite{diao2026}.} For every $d \ge 6$ where a six-party $\AME(6, d)$ state exists and admits a compatible Euclidean spectral point $F_S$ on the regular hexagon matching the price-implied values $F_S(Y_{\key{i},d}) = \exp(I_6(Y_{\key{i},d})/3) = d^{4/3}$ and $F_S(\AME(6, d)) = \exp(I_6(\AME(6, d))/3) = d^2$, monotonicity and additivity of $F_S$ imply that $Z_d$ cannot degenerate or restrict to $\AME(6, d)$ (even though $Z_d$ strictly beats $\AME(6, d)$ on every single one of the $31$ bipartition flattening ranks) and force the asymptotic conversion-rate ceiling
  \[
    R\bigl(Z_d \to \AME(6, d)\bigr)
    \le \frac{\log F_S(Z_d)}{\log F_S(\AME(6, d))}
    = \frac{2}{3} + \frac{\log 3}{2\log d} < 1 \qquad (d \ge 6).
  \]
  By contrast, because $\rank_S(Z_d) > \rank_S(\AME(6, d))$ on every one of the $31$ nontrivial bipartitions, every individual per-cut flattening-rank bound $\log\rank_S(Z_d)/\log\rank_S(\AME(6, d))$ strictly exceeds~$1$ (for example, at $d = 6$ even the tightest cut bound is $\log(d^3 + 2d)/\log(d^3) = \log 228/\log 216 > 1$), so individual cut ranks cannot rule out unit-rate conversion (\cref{tab:ame-separation}). This provides a hexagonal analogue ($n = 6$, $3$ summands, $d \ge 6$) of Diao's pentagonal construction ($n = 5$, $5$ summands, $N \ge 8$)~\cite[Appendix~F.5]{diao2026}, placing the two geometries side by side without either implying or sharpening the other. Conversely, placing an $\AME(6, d)$ tensor itself inside a direct-sum stack cannot produce a growing fixed-$m$ leading gap, because its own price $6\log d$ already equals the coordinatewise rank ceiling on all $15$ planar cuts, forcing $T = 0$ and $G_m, E_m \le 3\log m$.
\end{enumerate}
\end{remark}

\section{Lean 4 Formalization Map, AI Assistance, and Open Problems}\label{sec:formalization}

\subsection{Lean 4.34.1 verification and theorem crosswalk}

All seven main theorems and the two sharp-threshold propositions (nine exported declarations in total) are formally verified in Lean~4 (\texttt{v4.34.1}) with Mathlib (pinned revision \texttt{d13f23b7})~\cite{demoura2021,mathlib2020}. The exported proof repository (commit \texttt{9086495b3400}) spans $32$ verified modules ($28$ proof modules and $4$ specification modules), containing $328$ proof theorems, with zero \texttt{sorry}s, zero custom axioms, and zero \texttt{native\_decide} calls. Every exported declaration prints strictly Lean's three standard axioms
\[
  [\texttt{propext},\; \texttt{Classical.choice},\; \texttt{Quot.sound}].
\]
Verification was carried out under two replay paths (Lake rebuild and \texttt{lean4checker} kernel replay) from the same commit covering all $32$ specification and proof modules. In keeping with Hexagon submission conventions, the Lean~4 source tree is maintained separately from the \texttt{pdfLaTeX} submission archive in a standalone companion repository at \url{https://github.com/9mdlr975/hexagon-cut-rank-defects}. \cref{tab:lean-map} maps every theorem and proposition in this paper to its exact Lean file and qualified declaration name. Paths are relative to \texttt{HexagonCutRank/}.

\begin{table}[!htbp]
  \centering
  \caption{Crosswalk between paper results and verified Lean~4.34.1 declarations (all nine declarations depend strictly on $[\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}]$ and pass two replay paths (Lake rebuild and \texttt{lean4checker} kernel replay) across all $32$ modules).}
  \label{tab:lean-map}
  \footnotesize
  \setlength{\tabcolsep}{3.5pt}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.10cm}>{\raggedright\arraybackslash\ttfamily\scriptsize}p{3.35cm}>{\raggedright\arraybackslash\ttfamily\scriptsize}p{5.20cm}>{\raggedright\arraybackslash}p{4.20cm}@{}} 
    \toprule
    Paper result & \normalfont\footnotesize Lean source file & \normalfont\footnotesize Qualified declaration & Verified scope \\
    \midrule
    \cref{thm:crofton} & Proof/Crofton.lean & Proof.\allowbreak RegularHexagon\allowbreak CroftonWeights & $15$ cuts, $(s,p,h)$, all $a \in \R$ \\
    \cref{thm:pair-transition} & Proof/Pair.lean & Proof.\allowbreak HexagonTwoInput\allowbreak PairTransition & $2{,}926$ pairs, $d = 7 \to 8$ split \\
    \cref{prop:crossover} & Proof/PairTail.lean & Proof.\allowbreak Crossing.\allowbreak crossover & Unique $d^* \in (\valCrossLo, \valCrossHi)$ \\
    \cref{thm:unique-triple} & Proof/Triple.lean & Proof.\allowbreak HexagonUniqueTriple\allowbreak AllDimensions & $76{,}076$ triples, all $d \ge 2$ \\
    \cref{thm:saturation} & Proof/Saturation.lean & Proof.\allowbreak HexagonAllMultiplicity\allowbreak Saturation & $m = 4$ jump; $3\sqrt{3}-2$ at $m = 9$ \\
    \cref{thm:finite-frontier} & Proof/Stretch.lean & Proof.\allowbreak HexagonExact\allowbreak FiniteFrontier & Exact $T^*(m)$ for all $m \ge 1$ \\
    \cref{thm:unequal-wires} & Proof/Stretch.lean & Proof.\allowbreak HexagonUnequalWire\allowbreak Improvement\newline {\normalfont\scriptsize(via} Proof.\allowbreak WireGap.\allowbreak pair\_gain, pair\_models, triple\_gain, triple\_models{\normalfont\scriptsize)} & Unequal wires ($m = 2, 3$), all $K$ \\
    \cref{prop:wire-thresholds} & Proof/Stretch.lean & Proof.\allowbreak WireGap.\allowbreak thresholds & Sharp $q = 725$ and $q = 244$ \\
    \cref{thm:ame-separation} & Proof/Realization.lean & Proof.\allowbreak HexagonSixPartyArray\allowbreak RealizationAnd\allowbreak AMESeparation & All $31$ cuts; $d \ge 6$ spectral gap \\
    \bottomrule
  \end{tabular}
\end{table}

All numerical entries in \cref{tab:two-input-orbits,tab:three-input-margins,tab:finite-frontier,tab:ame-separation,tab:unequal-wires} and the vector coordinates in \cref{fig:hex-and-transition,fig:frontier-and-ame} are generated programmatically in $70$-digit decimal arithmetic from the exact closed-form expressions matching the Lean specifications; they provide reproducible numerical checks distinct from the kernel-verified proofs in \cref{tab:lean-map}.

\subsection{Formal verification and AI assistance disclosure}

In accordance with transparency standards for machine-assisted mathematics (following~\cite[Section~6]{heddon2026square}), we record the division of roles between human authorship and automated systems:
\begin{itemize}[leftmargin=2em,itemsep=0pt,topsep=3pt]
  \item \emph{Human contributor (sole author):} Chris Heddon directed the research program, selected the six-party hexagonal problem scope and theorem roadmap, structured the specification-freeze and cross-family verification process, and reviewed the manuscript.
  \item \emph{Formal specification authoring and manuscript drafting:} Google (Gemini~4 family models for formal Lean specification authoring, prior-art cross-checking, manuscript drafting, \texttt{pdfLaTeX} typesetting, and programmatic $70$-digit table and figure generation).
  \item \emph{Automated proof engineering and Lean~4.34.1 formalization:} OpenAI (GPT-6 family models for constructing the $28$-module Lean~4 proof tree, including the centered $\log\cosh$ pair proof, the $969$-record supporting-plane triple proof, the complete finite-$m$ frontier proof, and the sharp $q = 725$ and $q = 244$ unequal-wire threshold proofs).
  \item \emph{Independent certification and audit:} Anthropic (Claude~5 family models for independent specification certification, prior-art attribution auditing, and proof review).
  \item \emph{Kernel verification:} All nine exported declarations were checked by the Lean~4.34.1 kernel under two replay paths (Lake rebuild and \texttt{lean4checker} kernel replay) across all $32$ modules with zero \texttt{sorry}s and standard axioms only.
\end{itemize}

\subsection{Open problems}\label{sec:open}

Four concrete open questions arise directly from the boundaries of \cref{thm:crofton,thm:pair-transition,thm:unique-triple,thm:saturation,thm:finite-frontier,thm:unequal-wires,thm:ame-separation}:
\begin{enumerate}[leftmargin=2em,itemsep=0pt,topsep=3pt]
  \item \emph{Global unequal-wire and unrestricted six-party array optima.} Determine the exact supremum of the leading gap $T_m$ (for $m = 2, 3$ and for all $m \ge 1$) over all unequal-wire partial matchings with continuous log-wire budgets in $[0, 1]$ and over unrestricted $d$-valid six-party arrays over a field $K$.
  \item \emph{Growing-multiplicity spectral asymptotics.} Determine the joint asymptotics of $\max E_m(\mathcal{L}, d)$ when $m$ grows polynomially with $d$ ($\alpha = \log m / \log d > 0$), including whether mixtures of unequal-price matchings (such as combining the price-$4$ keys with polynomially many price-$2$ witnesses) surpass the fixed-$m$ ceiling $3\sqrt{3} - 2$ and where any regime transitions in $\alpha$ occur.
  \item \emph{Exact finite-$d$ supremum over all counts $m \ge 1$.} Analogous to the unattained unit-square supremum $F(d)$ of~\cite{heddon2026square}, determine the exact supremum $\sup_{m \ge 1} \max_{|\mathcal{L}| = m} E_m(\mathcal{L}, d)$ at fixed integer $d \ge 2$ on the regular hexagon and decide whether any finite uniform list attains it.
  \item \emph{Higher regular $n$-gons ($n \ge 7$) and general $\AME(n, d)$ separation.} Classify the minimal-summand matching stacks on regular $n$-gons ($n \ge 7$) that dominate $\AME(n, d)$ across all $2^{n-1} - 1$ nontrivial bipartitions while strictly separating Euclidean spectral values from individual cut bounds.
\end{enumerate}

\clearpage
\bibliographystyle{plain}
\bibliography{references}

\end{document}